\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=136mm,textheight=204mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{21,43,69}
\definecolor{sea}{RGB}{0,98,97}
\definecolor{clay}{RGB}{143,65,30}
\hypersetup{pdftitle={Generic border subrank and the limits of one-parameter degenerations},pdfauthor={},pdfsubject={Multilinear algebra and algebraic geometry},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\co}{\operatorname{codim}}
\newcommand{\hm}{Q_{\mathrm{HM}}}
\newcommand{\bs}{\underline{Q}}
\newcommand{\nn}{\mathbf n}
\newcommand{\aaat}{\mathbf a}
\newcommand{\xx}{\mathbf x}
\newcommand{\uu}{\mathbf u}
\newcommand{\pp}{\mathbf p}
\newcommand{\zz}{\mathbf 0}
\newcommand{\ee}{\mathbf 1}
\newcommand{\TT}{\mathcal T}

\newcommand{\HH}{\mathcal H}
\newcommand{\cB}{\mathcal B}
\newcommand{\WW}{\mathcal W}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\stk}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{Tag #1}}
\newcommand{\doo}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Generic border subrank and the limits of one-parameter degenerations\par}
\end{center}

\begin{abstract}
A tensor with six binary slots and two slots of dimension four can degenerate to a diagonal of size two even though every one-parameter subgroup producing a diagonal gives size at most one. In six slots we obtain a separation at size four. Both constructions work over every algebraically closed field. They use two moving subspaces and interpolation on matchings.

For general tensors the two notions agree to leading order. In fixed order $d\ge3$ and equal side $n$, both generic values are
\[
 (n/c_d)^{1/(d-1)}+O_d(\log n)
\]
for the same field-independent variational constant. In order three both are at least $5\sqrt{n/3}-O(1)$. The dimension of the maximal border subrank locus is $(1-1/d)n^d+O_d(n^{d-1})$.

More generally we give a common asymptotic codimension formula for all intermediate loci in rectangular formats. A box count gives necessary conditions by valuation theory. The same count controls the rank deficiency of an incidence projection through flattenings of a functional supported on the prescribed entries. Rounding simultaneous marginal distributions gives uniform error estimates.
\end{abstract}


\tableofcontents

\section{Results and context}\label{sec:intro}

An algorithm for extracting several independent products from one multilinear map can use a family of linear substitutions with a parameter. The parameter permits poles in the separate substitutions as long as they disappear from the output. How much does it matter that the directions of the substitutions can vary? We study this question for a single tensor. The answer depends on whether we consider individual tensors or general points of a tensor space.

Let $K$ be an algebraically closed field. All algebraic closures of sets in this paper are Zariski closures. Write $\TT_{\nn}$ for the space of $d$-linear forms on $K^{n_1},\ldots,K^{n_d}$, and let
\[
 \Delta_r(x_1,\ldots,x_d)=\sum_{i=1}^r x_{1,i}\cdots x_{d,i}.
\]
In a larger format the same symbol denotes its extension by zero on all other basis tuples. We take $d\ge3$. Our convention on one-parameter subgroups is the one in the third question of Biaggi, Chang, Draisma and Rupniewski \cite[\S7]{BCDR}.

\begin{definition}\label{def:three}
For $T\in\TT_{\nn}$ write $Q(T)$ for the greatest $r$ such that linear substitutions $A_j:K^r\to K^{n_j}$ give
\[
 T(A_1x_1,\ldots,A_dx_d)=\Delta_r(x_1,\ldots,x_d).
\]
The border subrank $\bs(T)$ permits $\Delta_r$ in the closure of these restrictions. The Hilbert--Mumford subrank $\hm(T)$ is the greatest $r$ such that a one-parameter subgroup of the product of the general linear groups has a limit on $T$ equivalent to the padded $\Delta_r$. Equivalence means independent invertible substitutions. All three values are zero for the zero tensor.
\end{definition}

When testing $\hm$ one can select arbitrary bases in all slots, multiply each coordinate by an integral power of $t$ in those bases and apply independent fixed output changes. Section~\ref{sec:frames} proves the corresponding normal form and
\begin{equation}\label{eq:chain}
 Q(T)\le\hm(T)\le\bs(T)\le\min_j n_j .
\end{equation}

\subsection{A pointwise separation}

\begin{theorem}\label{thm:first}
There exists a tensor in the format
\[
 2\times2\times2\times2\times2\times2\times4\times4
\]
with $Q=\hm=1$ and $\bs=2$. There is also a tensor in the format
\[
 4\times4\times4\times4\times8\times8
\]
with $\bs=4$ and $\hm\le3$. Strict separation is possible in every order at least six and at arbitrarily large target sizes as the order varies.
\end{theorem}

The first example admits a degeneration with all but two local substitutions constant. The varying substitutions trace graphs of scalar multiples of the identity. A cancellation of two first-order terms holds identically on those graphs. A cocharacter trying to repeat this cancellation has to obey vanishing conditions on fixed vectors. We arrange sufficiently many of these conditions to make an interpolation polynomial vanish. Its coefficients then annihilate a required diagonal entry.

The issue is that arbitrary bases need not preserve the sparse support in which the polynomial has been placed. A flag argument with a constant sum of coordinate labels restores exactly the evaluations needed for interpolation. It uses a pivot permutation in each small slot and places no restriction on how the two large slots were diagonalized.

The separation gives a positive answer to \cite[\S7(3)]{BCDR}. It leaves orders three, four and five open here. We do not assert minimality of the formats or an unbounded numerical gap between the two subranks.

\subsection{The two generic values}

For $r\le\min_j n_j$ set
\[
 \cB_{\nn,r}=\{T\in\TT_{\nn}:\bs(T)\ge r\},
 \qquad
 \HH_{\nn,r}=\{T\in\TT_{\nn}:\hm(T)\ge r\}.
\]
Dimension of a constructible set means dimension of its closure in affine space. For equal sides abbreviate the subscript $\nn$ by $n$. Write $b_d(n),h_d(n)$ for the values of $\bs,\hm$ on a nonempty Zariski open subset, respectively. Constructibility and irreducibility justify this notation.

\begin{theorem}\label{thm:generic}
There is a real constant $c_d$ depending only on $d$, given by the finite-array infimum in Definition~\ref{def:constant}, such that
\begin{align}
 b_d(n)&=(n/c_d)^{1/(d-1)}+O_d(\log(2n)),\\
 h_d(n)&=(n/c_d)^{1/(d-1)}+O_d(\log(2n)).
\end{align}
The bounds
\begin{equation}\label{eq:c-bounds}
 \frac1{d^2}\ \le\ c_d\ <\ d^{-2+1/d}
\end{equation}
hold. For $d=3$ one has $c_3<3/25$ and
\[
 5\sqrt{n/3}-O(1)\ \le\ h_3(n)\ \le\ b_3(n)
 \ \le\ 3\sqrt n+O(1).
\]
All implied constants in the paper are independent of the field.
\end{theorem}

We obtain the strict upper bound on $c_d$ by spreading the negative weights over all $d$ rows. This gives a particular one-variable maximization bounding the infimum from above. We do not identify its optimizer with the optimizer of the original variational problem.

For ordinary subrank, Derksen, Makam and Zuiddam \cite{DMZ} obtained the generic growth rate using tensor-space spanning questions. Pielasa, \v Safr\'anek and Shatsila \cite[Theorem~3.7]{PSS} determined the exact generic value. In equal sides their formula is
\[
 \floor{(dn-d+1)^{1/(d-1)}}.
\]
Thus in every fixed order at least three a general tensor already has a strict leading-order improvement over ordinary subrank using one cocharacter. For this comparison we also give an elementary dimension argument.

Biaggi et al.\ proved the matching growth order for generic border subrank and established a strict improvement over ordinary subrank in order three \cite[Theorems~2--4]{BCDR}. Their second question in \S7 asks how precisely the generic border value can be determined. Theorem~\ref{thm:generic} specifies a leading term with a logarithmic additive error. The variational constant is left unevaluated and the error can encompass several consecutive values.

\subsection{The largest target and intermediate targets}

\begin{theorem}\label{thm:largest}
For fixed $d\ge3$,
\[
 \begin{aligned}
 \dim\HH_{n,n}&=(1-1/d)n^d+O_d(n^{d-1}),\\
 \dim\cB_{n,n}&=(1-1/d)n^d+O_d(n^{d-1}).
 \end{aligned}
\]
In particular the cubic coefficient asked for in \cite[\S7(1)]{BCDR} is $2/3$.
\end{theorem}

Chang's lower bound \cite[Theorem~1.4]{Chang} already gives this leading coefficient from below for the three-factor border locus over the complex numbers. Our proof includes an elementary affine subspace attaining the coefficient for $\hm$ in every order. The main point in this regime is the upper bound for arbitrary degenerations.

Put $\xx=(n_j/r^{d-1})_{j=1}^d$. A nonnegative, coordinatewise nonincreasing function $\Phi_d$ on $\R_{\ge0}^d$ will be defined in Section~\ref{sec:boxes}. It is an infimum of maximum excesses of counts over coordinate boxes.

\begin{theorem}\label{thm:profile}
For $2\le r\le\min_j n_j$ one has
\[
 \begin{aligned}
 \co\cB_{\nn,r}&=r^d\Phi_d(\xx)+O_d(r^{d-1}\log(2r)),\\
 \co\HH_{\nn,r}&=r^d\Phi_d(\xx)+O_d(r^{d-1}\log(2r)).
 \end{aligned}
\]
The errors are uniform in the $n_j$. For every $\xx\ge\zz$ one has
\[
 (1/d-\textstyle\sum_j x_j)_+\ \le\ \Phi_d(\xx)
 \ \le\ 1/d.
\]
Here $s_+=\max(s,0)$.
\end{theorem}

When $n_j/r^{d-1}$ converge to fixed positive limits, the normalized codimensions tend to the same number. If that number is positive the two unnormalized codimensions are asymptotically equivalent. At a zero of $\Phi_d$, an error small relative to $r^d$ need not give generic attainability. We therefore prove a separate estimate that forces the differential of an incidence projection to be onto.

\subsection{Guide to the proofs}

Sections~\ref{sec:frames}--\ref{sec:explicit} treat the individual examples. The comparison between geometry and array counts for the other theorems has three steps.

\begin{enumerate}
\item An arbitrary arc of restrictions gives weights and forced entries on constant frames. The limiting diagonal can be in mixed bases. A uniform-marginal argument supplies a list of nonpositive columns after copying labels. No perfect matching in the limiting support is needed.
\item We vary frames against independent outside slices. An obstruction to surjectivity has flattening ranks $a_j$. Its values on a box with side lengths $a_j$ determine the obstruction once we fix its kernels. This reintroduces exactly the boxes in the necessary conditions.
\item The number of columns in the variational problem can be arbitrarily large. Simultaneous rounding of prefixes in $d$ orders transfers the estimates to the desired target size. Controlling discrepancy in each marginal suffices even though the nonpositive sum involves all $d$ rows.
\end{enumerate}

Sections~\ref{sec:codim} and \ref{sec:generic} assemble the estimates, and Section~\ref{sec:symmetric} gives the explicit improvement in \eqref{eq:c-bounds}. We always allow independent substitutions. Symmetry of the weights refers only to equal marginal distributions. Symmetric subrank, studied for instance in \cite{CFTZ,BDNS}, requires a different class of substitutions.

\section{Cocharacters and frames}\label{sec:frames}

\subsection{Conventions for the group action}

Let $V_j=K^{n_j}$. We identify a form with an element of
$\bigotimes_{j=1}^d V_j^*$. If the general linear groups act on vectors on the left, the induced action on forms is
\[
 ((g_1,\ldots,g_d)\cdot T)(x_1,\ldots,x_d)
     =T(g_1^{-1}x_1,\ldots,g_d^{-1}x_d).
\]
The weights used below are substitution exponents. Thus for weight $w$ of a basis vector in a substitution, the corresponding cocharacter on input vectors has weight $-w$. Inversion of a cocharacter merely changes this convention.

A frame of length $r$ in $V_j$ is a list of $r$ independent vectors. It gives an injective map $K^r\to V_j$. If $\Delta_r$ is an exact restriction then every local substitution is a frame. Indeed the flattening in slot $j$ of the result has rank $r$ and factors through that substitution. The same flattening bound on $r$ holds for border subrank since matrices of rank at most $n_j$ form a closed set. Extending the frames of an exact restriction to bases and assigning weights zero on the frames and one elsewhere gives the first inequality of \eqref{eq:chain}.

If a limit gives a padded diagonal of size $q$, a fixed restriction to size $r\le q$ can be applied after taking the limit. At nonzero parameter this operation consists of independent substitutions into $T$. Its value at zero belongs to their closure. This proves the second inequality in \eqref{eq:chain}. The argument uses the fact that the target size can be reduced for the border condition. We next give an analogous fact for a single cocharacter.

\begin{lemma}[Invariant factor lines]\label{lem:factor}
Suppose
\[
 H=\sum_{i=1}^q \ell_{1,i}\otimes\cdots\otimes\ell_{d,i}
\]
where the forms in every slot are independent. If a cocharacter fixes $H$, it preserves each line $K\ell_{j,i}$.
\end{lemma}

\begin{proof}
Choose distinct slots $j,k$ and regard $H$ as a linear map from the tensor product of the remaining input spaces to $V_j^*\otimes V_k^*$. Its image is
\[
 U_{jk}=\Span\{\ell_{j,i}\otimes\ell_{k,i}:1\le i\le q\}.
\]
In fact at least one slot remains, and contractions by dual basis vectors in the remaining slots isolate each summand. This is where $d\ge3$ is used.

Complete both independent lists of forms to bases. A linear combination of the displayed products has matrix rank equal to the number of its nonzero coefficients. The rank-one lines in $U_{jk}$ are consequently the $q$ displayed lines. They are preserved as a set by the cocharacter since the image and matrix rank are preserved. A morphism from the irreducible variety $\Gm$ into that finite set is constant. Evaluating at the identity shows that each product line is fixed individually. Its two lines of factors are recovered by the two flattenings of the product. Taking all pairs of slots gives the assertion.
\end{proof}

A cocharacter fixes its limit. For every $a\ne0$ we have
\[
 \lambda(a)\lim_{t\to0}\lambda(t)T
   =\lim_{t\to0}\lambda(at)T=\lim_{t\to0}\lambda(t)T .
\]
The limit here means extension of the orbit map to $t=0$. A representation of $\Gm$ decomposes into weight spaces over $K$. One can see this directly by expanding the orbit of each vector as a finite Laurent polynomial. Comparing coefficients in the group law makes the coefficient of $t^m$ a vector of character $a\mapsto a^m$. Evaluation at $1$ expresses the original vector as their sum. This works also when the characteristic divides a nonzero weight.

\begin{proposition}[Frame test]\label{prop:frame}
Let $1\le r\le\min n_j$. Then $\hm(T)\ge r$ if and only if there are frames $(b_{j,1},\ldots,b_{j,r})$ and integers $w_{j,i}$ with
\begin{equation}\label{eq:columns}
 \sum_{j=1}^d w_{j,i}=0\qquad(1\le i\le r)
\end{equation}
such that the following test holds. For $I=(i_1,\ldots,i_d)$ put
\[
 b_I=(b_{1,i_1},\ldots,b_{d,i_d}),\qquad
 w(I)=\sum_j w_{j,i_j}.
\]
On every tuple with $w(I)\le0$ require
\begin{equation}\label{eq:test}
 T(b_I)=(\Delta_r)_I .
\end{equation}
\end{proposition}

\begin{proof}
For a limit of size $q\ge r$, Lemma~\ref{lem:factor} shows that the factor forms are eigenforms. In each slot complete them within their weight spaces to an eigenbasis of the dual. Take the dual input bases. In those coordinates each coefficient of $T$ is multiplied by a single Laurent monomial. A negative power must have zero coefficient. The weight-zero terms are exactly the limit. Each of the $q$ matched coefficients survives with value one, absorbing any original nonzero scalars into the chosen factor forms. Keep the first $r$ matched positions in each slot. This proves the test.

Conversely complete the frames to bases. Let $B$ bound the absolute values of all frame weights. Give every new vector the same positive substitution exponent $M>dB$. Any tuple involving a new vector has positive weight. Equations \eqref{eq:columns}--\eqref{eq:test} now say precisely that the padded diagonal is the limit. The powers specify a single cocharacter of the full product group.
\end{proof}

\begin{corollary}\label{cor:construct}
The two loci $\HH_{\nn,r}$ and $\cB_{\nn,r}$ are constructible. The generic values are well-defined.
\end{corollary}

\begin{proof}
The frame test has finitely many sign patterns of tuple sums. For each pattern realizable by integral weights satisfying \eqref{eq:columns}, equations \eqref{eq:test} and openness of the frame condition give a constructible incidence. Apply Chevalley's theorem \cite[Tag 054K]{Stacks} and take the finite union. For $\cB_{\nn,r}$ use \cite[Proposition~1]{BCDR}. The restriction and padded orbit-closure conventions there agree by the argument below. A dense constructible subset of an irreducible variety contains a nonempty open set. Apply this fact to the finite stratifications by each value.
\end{proof}

For the equivalence of the border conventions, pad the $n_j$-by-$r$ matrices by zero columns. The full endomorphism space has the invertible locus as a dense open set. Evaluation of the restrictions is polynomial, so each padded restriction lies in the closure of the full orbit of $T$. Conversely restriction to the first $r$ coordinates is polynomial and maps the orbit into the restrictions. Applying it to a padded diagonal in the orbit closure proves the converse.

\begin{remark}
The usual Hilbert--Mumford criterion concerns meeting a closed invariant target. See \cite{Kempf,BHMR} for the role of cocharacters in orbit geometry. A prescribed diagonal orbit here need not be closed. In particular one can drive every nonzero diagonal to zero by a scalar in one slot. The criterion for a closed target does not supply Proposition~\ref{prop:frame} for arbitrary border degenerations.
\end{remark}

\section{Interpolation on disjoint matchings}\label{sec:matching}

Fix an alphabet $[r]=\{1,\ldots,r\}$ with $r\ge2$, and a word length $m\ge2$. A matching is a family of $r$ words in $[r]^m$ such that reading in any one position gives each letter exactly once. We impose an extra condition. There are disjoint matchings
\[
 M_0,M_1,\ldots,M_p\qquad(p\ge2r)
\]
and a number $L$ such that
\begin{equation}\label{eq:constant}
 \sum_{j=1}^m J_j=L
 \qquad\text{for every }J\in \mathcal S=\bigcup_{\nu=0}^p M_\nu.
\end{equation}
Necessarily $L=m(r+1)/2$, by summing over $M_0$. Nothing changes if each alphabet is shifted by a constant, with the corresponding adjustment of $L$. We shall also use labels starting at zero.

The constant sum makes the support an antichain for coordinatewise order. An antichain alone would allow incomparable words of different sums. Here we also use the total sum over a matching that is known only after a change of bases. For related uses of antichains and tight supports in tensor theory see \cite{CVZ,CGLVW,CLZ}.

\begin{theorem}[Matching construction]\label{thm:matching}
Under \eqref{eq:constant}, for every $s\ge0$ there is a tensor with $m+s$ slots of dimension $r$ and two slots of dimension $2r$ for which
\[
 \bs(T)=r,\qquad \hm(T)<r .
\]
There is a border degeneration with constant substitutions in the $m+s$ small slots and entries of degrees between $-1$ and $1$ in the other two substitutions.
\end{theorem}

We construct the tensor and prove the border assertion first. Section~\ref{sec:pivots} excludes a cocharacter attaining $r$.

\subsection{A polynomial with a constrained zero set}

Name the words in the distinguished matching $M_0$ by $P_i$, $1\le i\le r$. The initial $m$ slots have distinguished standard bases. Write $Y$ for a tuple of inputs of the remaining $2+s$ slots, in the order
\[
 Y=((u,u'),(v,v'),z_1,\ldots,z_s),
\]
where $u,u',v,v',z_h\in K^r$. Put
\[
 c_i=\prod_{h=1}^s (z_h)_i ,
\]
using the empty product convention. Consider the polynomial
\begin{equation}\label{eq:poly}
 F_Y(X)=\sum_{i=1}^r c_i
 \left((u'_i v_i-u_i v'_i)X^{2i-2}
             +u'_i v'_i X^{2i-1}\right).
\end{equation}
The odd powers serve a separate purpose from the even ones. For fixed vectors the even coefficients express proportionality of two pairs of coordinates. The odd coefficients impose an additional product constraint.

\begin{lemma}\label{lem:vanish}
If $F_Y(X)=0$ as a polynomial, then $c_i u'_i v_i=0$ for every $i$.
\end{lemma}

\begin{proof}
For $c_i=0$ this is automatic. Otherwise vanishing of the two indicated coefficients gives
\[
 u'_i v_i=u_i v'_i,\qquad u'_i v'_i=0.
\]
If $u'_i=0$ the conclusion follows immediately. If $v'_i=0$, use the first equality. This argument includes characteristic two.
\end{proof}

Choose pairwise distinct $\xi_J\in K$ for $J\in\mathcal S\setminus M_0$. Such choices exist because $K$ is infinite. In the first $m$ slots let $e_J$ denote the tuple of standard vectors for the word $J$. The following equations specify the coefficients of the tensor in these slots.
\begin{equation}\label{eq:interpolate}
 T(e_J,Y)=
 \begin{cases}
   c_i u'_i v_i & J=P_i,\\
   F_Y(\xi_J) & J\in\mathcal S\setminus M_0,\\
   0 & J\notin\mathcal S.
 \end{cases}
\end{equation}
Each expression is multilinear in the slots of $Y$, including the two slots which are direct sums. Thus the prescription determines a tensor of the indicated format.

\begin{corollary}[Vanishing at fixed inputs]\label{cor:fixed}
Fix $Y$. If the contractions at any $2r$ distinct words of $\mathcal S\setminus M_0$ vanish, then $T(-,Y)$ vanishes identically as a form in the first $m$ slots.
\end{corollary}

\begin{proof}
The indicated evaluations give $2r$ distinct roots of $F_Y$, of degree at most $2r-1$. All its coefficients vanish. Lemma~\ref{lem:vanish} handles $M_0$ and \eqref{eq:interpolate} gives the conclusion everywhere else.
\end{proof}

\subsection{A family of moving restrictions}

For $t\ne0$ make the substitutions
\begin{equation}\label{eq:move}
 u\longmapsto(t^{-1}u,u),\qquad
 v\longmapsto(v,tv).
\end{equation}
The image subspaces in the two large slots are graphs with slope $t$. In the first substitution the common factor $t^{-1}$ is included in the choice of basis of the graph. On these inputs the two kinds of coefficients in \eqref{eq:poly} become
\[
 c_i(u_i v_i-t^{-1}u_i\,t v_i)=0,\qquad
 c_i u_i\, t v_i=t c_i u_i v_i .
\]
The contraction at $P_i$ remains $c_i u_i v_i$. Hence the parameterized tensor has only a constant term and a term divisible by $t$.

After fixed permutations of the first $m$ standard bases sending $P_i$ to the constant word of letter $i$, its value at zero is $\Delta_r$. The usual flattening bound proves $\bs(T)=r$. In particular the degeneration is regular at the level of the output even though one input substitution has a pole.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.91,>=Latex,thick]
\draw[->,ink] (0,0)--(4.2,0) node[right] {$u$};
\draw[->,ink] (0,0)--(0,2.6) node[above] {$u'$};
\draw[sea] (0,0)--(3.7,2.2);
\draw[sea!73] (0,0)--(3.7,1.15);
\draw[sea!45] (0,0)--(3.7,.45);
\draw[->,clay] (3.15,1.68) to[bend left=18] (3.15,.53);
\node[clay,below] at (2.1,-.12) {$u'=tu$};
\begin{scope}[xshift=6.1cm]
\draw[->,ink] (0,0)--(4.2,0) node[right] {$v$};
\draw[->,ink] (0,0)--(0,2.6) node[above] {$v'$};
\draw[sea] (0,0)--(3.7,2.2);
\draw[sea!73] (0,0)--(3.7,1.15);
\draw[sea!45] (0,0)--(3.7,.45);
\draw[->,clay] (3.15,1.68) to[bend left=18] (3.15,.53);
\node[clay,below] at (2.1,-.12) {$v'=tv$};
\end{scope}
\end{tikzpicture}
\caption{The two image subspaces in a coordinate plane. The slopes move together, which cancels $u'v-uv'$ on the product of the graphs. The normalization of the first frame retains a nonzero coefficient $u'v$ in the limit.}
\label{fig:graphs}
\end{figure}

Degenerations with some fixed local maps occur in the study of partial degeneration \cite{CGLS}. The present distinction concerns the target of a single cocharacter, allowing fixed changes of basis in all the ambient slots. In particular the mere appearance of a pole or a moving subspace in \eqref{eq:move} does not prove the separation. We must rule out a different description of the same target.

\section{The obstruction in arbitrary bases}\label{sec:pivots}

\subsection{Contractions with prescribed first nonzero word}

Suppose, towards a contradiction, that $\hm(T)=r$ for the tensor of \eqref{eq:interpolate}. Proposition~\ref{prop:frame} gives a frame in every slot. In each of the first $m$ slots the frame is a basis. Sort those bases by nondecreasing weight, independently in the slots. Denote the resulting vectors by $b_{j,a}$ and their weights by $w_{j,a}$ for $j\le m$. For a word $J$ write
\[
 b_J=(b_{1,J_1},\ldots,b_{m,J_m}),\qquad
 w(J)=\sum_{j=1}^m w_{j,J_j}.
\]
Here and only in the pointwise construction this sum uses just the first $m$ slots.

For each diagonal index $i$ let $Y_i$ be the tuple of corresponding frame vectors in the remaining slots, and write $A_i$ for the word of its frame vectors in the sorted first slots. The words $A_1,\ldots,A_r$ form a matching. The omitted weights of $Y_i$ sum to $-w(A_i)$. Since the last two large slots already distinguish the different diagonal terms, the frame test implies
\begin{align}
 T(b_{A_i},Y_i)&\ne0,\label{eq:pivot1}\\
 T(b_J,Y_i)&=0\quad\text{if }J\ne A_i,\quad w(J)\le w(A_i).
 \label{eq:pivot2}
\end{align}
This argument also explains the non-strict inequality. At a tied weight the coefficient is read in the limit, where it is zero unless the whole tuple is matched.

\begin{lemma}[Refinement]\label{lem:refine}
There exist real weights, strictly increasing in the sorted order of each slot and giving distinct sums on all $r^m$ words, for which \eqref{eq:pivot1}--\eqref{eq:pivot2} remain true.
\end{lemma}

\begin{proof}
Preserve every strict comparison of the old row weights and every strict comparison of word sums. These are finitely many open conditions at the old point. Inside this neighborhood choose an open subset splitting the ties in each row in the listed order. Distinct words have distinct linear forms for their weight sums on the space of perturbations. Removing the finitely many corresponding hyperplanes leaves a nonempty open subset. Any newly smaller word at $A_i$ was already tied or smaller, and both cases were covered by \eqref{eq:pivot2}.
\end{proof}

From now on $w$ denotes these comparison weights. Their use is purely to order contractions. We no longer seek a cocharacter with these weights or a new equality of total weights involving the $Y_i$.

\subsection{Column operations and support}

We need a basis in which each word has a well-defined leading standard coefficient. The permitted operations are dictated by \eqref{eq:pivot2}.

\begin{lemma}[Triangular changes]\label{lem:tri}
Independently in each of the first $m$ slots, replace $b_{j,a}$ by
\[
 \widetilde b_{j,a}
   =\gamma_{j,a} b_{j,a}+\sum_{c<a}\gamma_{j,a,c}b_{j,c},
   \qquad\gamma_{j,a}\ne0.
\]
Then \eqref{eq:pivot1}--\eqref{eq:pivot2} still hold. Such changes may be chosen so that the last nonzero standard coordinate of $\widetilde b_{j,a}$ is $\pi_j(a)$, where $\pi_j$ is a permutation.
\end{lemma}

\begin{proof}
In expanding a changed word, every term except the nonzero scalar multiple of the original word has strictly smaller weight by Lemma~\ref{lem:refine}. This gives both assertions on contractions.

For the second statement, process the columns in the given order. If the current last nonzero coordinate is the last nonzero coordinate of a previous column, subtract the appropriate multiple of that earlier column. Each such operation strictly decreases the last nonzero coordinate. The column cannot become zero by linear independence. Proceed until its last nonzero coordinate is new. At the end we have $r$ distinct coordinates among $r$ choices.
\end{proof}

Write $\pi(J)=(\pi_1(J_1),\ldots,\pi_m(J_m))$ and let $\sigma(J)$ be the sum of a word's letters. Expansion in the standard bases now has a leading word $\pi(J)$ with nonzero coefficient. All other words are weakly smaller in every coordinate and strictly smaller in at least one, so their sums are strictly smaller than $\sigma(\pi(J))$.

\begin{lemma}[Recovery of the support]\label{lem:recover}
For every $i$, $\pi(A_i)\in\mathcal S$. For every $J$ such that $\pi(J)\in\mathcal S$ there is a nonzero scalar $\beta_J$ with
\begin{equation}\label{eq:leading}
 T(\widetilde b_J,Y)=\beta_J T(e_{\pi(J)},Y)
 \quad\text{for all }Y.
\end{equation}
\end{lemma}

\begin{proof}
Nonvanishing at $A_i$ forces $\sigma(\pi(A_i))\ge L$ by \eqref{eq:constant}. Because the words $\pi(A_i)$ form a matching, their sums add to $rL$. Thus every sum is $L$. All lower words in the expansion then miss the support, so $\pi(A_i)$ belongs to $\mathcal S$. The same expansion proves \eqref{eq:leading} whenever the leading word lies in $\mathcal S$.
\end{proof}

It was unnecessary to show that a change of bases preserves the original interpolation matchings. In general even the matching of the putative diagonal may be distributed over several of them.

\subsection{One contraction and many roots}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:matching}]
Choose $i$ with $w(A_i)$ largest. Every matching $M$ in the first $m$ slots has the same mean weight
\[
 \frac1r\sum_{J\in M} w(J)
  =\frac1r\sum_{j=1}^m\sum_{a=1}^r w_{j,a}
  =\frac1r\sum_{h=1}^r w(A_h) < w(A_i).
\]
The last inequality is strict since $r\ge2$ and the $A_h$ have distinct weights. For each $\nu=1,\ldots,p$, apply this calculation to $\pi^{-1}(M_\nu)$. It contains a word $J(\nu)$ of strictly smaller weight than $A_i$. Consequently
\[
 0=T(\widetilde b_{J(\nu)},Y_i)
     =\beta_{J(\nu)} F_{Y_i}(\xi_{\pi(J(\nu))}).
\]
All $p$ arguments are distinct by disjointness. The contraction $Y_i$ is the same in all these equalities. Since $p\ge2r$, Corollary~\ref{cor:fixed} implies $T(-,Y_i)=0$. This contradicts \eqref{eq:pivot1} after the triangular changes.
\end{proof}

\begin{remark}
The proof continues to work for a collection of disjoint subsets of $\mathcal S\setminus M_0$, each supporting a probability distribution with uniform marginals. Indeed every such subset has the required mean weight, even after independently permuting letters. The argument needs $2r$ distinct roots, so using $2r$ disjoint subsets still suffices. This variant anticipates the role of uniform marginals for a general border degeneration.
\end{remark}

\section{Explicit formats}\label{sec:explicit}

\subsection{The binary tensor}

In length six take the binary words with three ones, using letters $0,1$. Complementation pairs the twenty words into ten disjoint matchings, each in the layer of sum three. The following five matchings suffice. Each pair of entries in a row is a word and its complement.
\[
\begin{array}{c@{\qquad}cc}
 \toprule
 &\text{first word}&\text{second word}\\
 \midrule
 M_0&000111&111000\\
 M_1&001011&110100\\
 M_2&001101&110010\\
 M_3&001110&110001\\
 M_4&010011&101100\\
 \bottomrule
\end{array}
\]
Use $s=0$ in Theorem~\ref{thm:matching}. At the eight interpolation words write the polynomial explicitly as
\[
  (u'_1v_1-u_1v'_1)+u'_1v'_1 X
       +(u'_2v_2-u_2v'_2)X^2+u'_2v'_2X^3 .
\]
The two special words have coefficients $u'_1v_1,u'_2v_2$, respectively. All entries outside the table are zero. This description works with any eight distinct parameters, including in characteristic two. Taking them to be consecutive integers reduced modulo the characteristic would in general destroy distinctness.

The border subrank is two by \eqref{eq:move}. Every nonzero tensor has ordinary subrank at least one by scaling a nonzero coefficient. Thus the obstruction to a size-two limit gives $\hm=Q=1$. The example distinguishes the two notions already at their first possible nontrivial target.

\subsection{Nine matchings on four letters}

Use the alphabet $\{0,1,2,3\}$, word length four, and the layer of sum six. Construct eight matchings as follows. For each $0\le c\le3$ let $f_c(a)$ be the representative in the alphabet of $c-a$ modulo four. The sum $a+f_c(a)$ is $c$ for $a\le c$ and $c+4$ for $a>c$. Partition the alphabet into the corresponding nonempty intervals, of which there are either one or two. Let $h_c$ be the length of the shortest interval. For $0\le j<h_c$ let $\rho_{c,j}$ rotate each interval cyclically by $j$ positions. Take the four words
\begin{equation}\label{eq:fourletters}
 \left(a,f_c(a),3-\rho_{c,j}(a),
                   3-f_c(\rho_{c,j}(a))\right),
 \qquad a=0,1,2,3.
\end{equation}
Each coordinate is a permutation. The sums of the first pair and of the pair subtracted from $(3,3)$ are identical, giving total six. The first two letters recover $c$, and the first and third then recover $j$ because it is less than the relevant interval length. Thus the $1+2+1+4$ matchings are disjoint.

For the ninth matching, use the words
\begin{equation}\label{eq:ninth}
 (0,2,1,3),\quad (2,0,3,1),\quad
 (1,3,0,2),\quad (3,1,2,0).
\end{equation}
Their sums are six and every coordinate uses all four letters. The first two entries force $c=2$ or $c=0$ in \eqref{eq:fourletters}. In either case only $j=0$ is available, which would give third coordinate $3-a$. This fails for all words of \eqref{eq:ninth}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.80]
\foreach \i in {0,1,2,3}{
 \node[ink] at (-.91,3-\i){$\i$};
 \node[ink] at (\i,3.91){$\i$};
 \node[ink] at (10.91,3-\i){$\i$};
 \node[ink] at (7+\i,3.91){$\i$};
}
\foreach \x in {0,7}{
 \foreach \j in {0,1,2,3,4}{
  \draw[ink!40] (\x+\j-.5,-.5)--(\x+\j-.5,3.5);
  \draw[ink!40] (\x-.5,\j-.5)--(\x+3.5,\j-.5);
 }
}
\foreach \x/\y in {2/3,0/1,3/2,1/0}{
 \fill[sea] (\x,\y) circle (.15);
 \fill[clay] (\x+7,\y) circle (.15);
}
\foreach \x/\y/\u/\v in {2/3/10/2,0/1/8/0,3/2/9/3,1/0/7/1}{
 \draw[->,>=Latex,thin,ink!65,shorten >=3pt,shorten <=3pt] (\x,\y)--(\u,\v);
}
\node at (1.5,-1.1){first pair};
\node at (8.5,-1.1){last pair};
\end{tikzpicture}
\caption{The additional matching. A cell gives the ordered pair (row, column), with the rows numbered from top to bottom. The arrows pair cells whose four coordinates sum to six.}
\end{figure}

Declare any one of the nine matchings special. On the other eight use $32$ distinct evaluation points. For a maximal diagonal word each of these eight matchings supplies a root of a polynomial of degree at most seven. This gives the six-slot example of Theorem~\ref{thm:first}. Taking $s=d-6$ gives strict separation in every order $d\ge6$.

\subsection{A family at all target sizes}

Fix $r\ge2$. For an integer $k\ge1$ take $m=kr$ and call a word balanced if each letter appears $k$ times. There are
\[
 N_{k,r}=\frac{(kr)!}{(k!)^r}
\]
balanced words. They have constant sum $kr(r+1)/2$. Simultaneously cycling the alphabet in every coordinate acts freely on the balanced words, with each orbit a matching. In particular Theorem~\ref{thm:matching} applies when
\[
 N_{k,r}\ge r(2r+1).
\]
One can always take $k=3$. For $r=2$ one has $N_{3,2}=20$, and
\[
 \frac{N_{3,r+1}}{N_{3,r}}
     =\frac{(3r+1)(3r+2)(3r+3)}6
     >\frac{(r+1)^2}{r^2}\qquad(r\ge2).
\]
Hence $N_{3,r}\ge 3r^2$ by induction. This finishes the proof of Theorem~\ref{thm:first}.

\begin{remark}[A restriction on the matching method]
With consecutive letters, three word positions and fixed total sum, the first two letters determine the third. At most $r^2$ words are available. The construction in Theorem~\ref{thm:matching} needs at least $r(2r+1)$ words, which rules out a direct three-position version with these requirements. This counting observation places no restriction on other possible five-slot constructions.
\end{remark}

\section{Weight arrays and boxes}\label{sec:boxes}

The remainder of the paper concerns dimensions and generic values. The weights here use all $d$ slots. The central quantity is the number of tuple sums of one sign in a box. A box can cost fewer frame parameters than the whole cube. This is why the total number of nonpositive sums alone may be insufficient for a generic bound.

\subsection{A finite optimization}

Let $k\ge1$ and let $w$ be an integer array with $d$ rows and $k$ columns. In each row the labels are $[k]$. Define
\begin{align}
 w(I)&=\sum_{j=1}^d w_{j,i_j},\\
 D(w)&=\{I=(i_1,\ldots,i_d)\in[k]^d : w(I)\le0\}.
\end{align}
Call $w$ admissible if $\sum_j w_{j,i}\le0$ for every $i$. Independent permutations of its rows' labels preserve counts up to relabelling. Such permutations can destroy admissibility, so we keep track of the original columns whenever we use this extra condition.

For a box $A=A_1\times\cdots\times A_d$ define the normalized mass and side lengths
\[
 v_w(A)=\frac{|D(w)\cap A|}{k^d},
 \qquad u_j(A)=\frac{|A_j|}{k}.
\]
Here the data of the $A_j$ are retained even if the Cartesian product is empty. Use the notation $|\uu|_1=\sum_j u_j$ for nonnegative vectors.

\begin{definition}\label{def:constant}
For every array, including arrays without the column condition, put
\begin{align}
 \tau(w)&=\max_{A_j\ne\varnothing}
       \frac{v_w(A)}{|\uu(A)|_1},\label{eq:tau}\\
 E_w(\xx)&=\max_{A_j\subseteq[k]}
       \big(v_w(A)-\xx\cdot\uu(A)\big),\qquad\xx\in\R_{\ge0}^d .
       \label{eq:excess}
\end{align}
Let $\WW_{d,k}$ consist of the admissible arrays and define
\begin{align}
 c_d&=\inf_{k\ge1}\ \inf_{w\in\WW_{d,k}}\tau(w),\\
 \Phi_d(\xx)&=\inf_{k\ge1}\ \inf_{w\in\WW_{d,k}} E_w(\xx).
\end{align}
For fixed $k$ these inner infima are minima because only $D(w)$ matters and there are finitely many possibilities.
\end{definition}

The zero array is admissible and has $\tau=1/d$. At the other extreme a hypothetical array with no nonpositive tuple would have $\tau=0$, but could never be admissible. The allowance of empty sets in \eqref{eq:excess} gives $E_w\ge0$. For $\xx=t\ee$ with $t\ge0$, the condition $E_w(t\ee)=0$ is precisely $\tau(w)\le t$.

\begin{lemma}[Prefixes]\label{lem:prefix}
Fix an order of increasing weight in each row, breaking ties arbitrarily. Both maxima can be taken over prefixes of these orders.
\end{lemma}

\begin{proof}
Fix the sizes and all sets except $A_j$. For each label in slot $j$, its contribution to the count is the number of tuples in the other sets whose weight is at most the negative of the label's weight. This contribution decreases weakly as the row weight increases. The replacement by the prefix of the same length cannot decrease the count. Repeat for each row. The penalties or denominator remain unchanged.
\end{proof}

\subsection{Fractional subsets and repeated labels}

Allow numbers $0\le p_{j,i}\le1$ in place of membership indicators. Define
\[
 u_j=\frac1k\sum_i p_{j,i},
 \qquad
 v=\frac1{k^d}\sum_{I\in D(w)}\prod_{j=1}^d p_{j,i_j}.
\]
These formulas treat labels in different rows independently even if they carry the same column index.

\begin{lemma}\label{lem:fractional}
For all these choices,
\begin{equation}\label{eq:frac}
 v\le\tau(w)|\uu|_1,\qquad
 v-\xx\cdot\uu\le E_w(\xx).
\end{equation}
For any prescribed $\uu\in[0,1]^d$ the largest possible $v$ is attained by taking prefixes and at most one fractional endpoint per row.
\end{lemma}

\begin{proof}
Choose independent Bernoulli subset memberships for every pair $(j,i)$ with probabilities $p_{j,i}$. The expectations of the side lengths and mass are the displayed quantities. Take expectations after multiplying through by the denominator in the first inequality. The inequality after multiplication is valid even for an empty side, as needed. The second inequality is already linear in the count and lengths. To optimize at prescribed masses use the same ordering of contributions as in Lemma~\ref{lem:prefix}, moving available mass to earlier labels until each row is a fractional prefix.
\end{proof}

Denote the largest mass at those prescribed lengths by $V_w(\uu)$. It is continuous and nondecreasing in each coordinate. In fact increasing one side by $\delta$ increases the mass by at most $\delta$ since the other side masses are at most one. In particular the crossing of a tie in row weights causes no discontinuity.

\begin{corollary}[Copy invariance]\label{cor:copy}
Replace every label in every row by $q$ identical copies for some fixed integer $q\ge1$, reordering the copies arbitrarily and independently in each row. For the resulting array $w'$ one has
\[
 V_{w'}=V_w,\qquad \tau(w')=\tau(w),\qquad
 E_{w'}(\xx)=E_w(\xx).
\]
\end{corollary}

\begin{proof}
Average each new fractional membership over the copies of its old label. This preserves masses because the product in the count separates over rows. Conversely any fractional choice can be copied on every new label. Apply Lemma~\ref{lem:fractional} for equality of the discrete extrema.
\end{proof}

\subsection{Cyclic comparisons}

\begin{lemma}\label{lem:cyclic}
Every admissible array has
\[
 \frac{|D(w)|}{k^d}\ge\frac1d,\qquad
 \tau(w)\ge\frac1{d^2}.
\]
Moreover, for a maximizing box of \eqref{eq:tau},
\begin{equation}\label{eq:den}
 |\uu|_1\ge\eta_d:=d^{(d-2)/(d-1)} .
\end{equation}
\end{lemma}

\begin{proof}
Choose $d$ column indices independently and uniformly, and place them in the $d$ rows in each of the $d$ cyclic orders. The sum of the $d$ resulting word weights is the sum of the chosen column sums, with multiplicity. At least one word has nonpositive weight. Each individual word is uniform in $[k]^d$, so taking expectations proves the first inequality. The full box proves the second.

Every box has
\[
 v_w(A)\le\prod_j u_j\le (|\uu|_1/d)^d.
\]
At a maximizer divide by $|\uu|_1$ and use the second inequality of the lemma. Solving for the sum gives \eqref{eq:den}.
\end{proof}

\begin{example}[One negative slot]\label{ex:negative}
For an integer $B>d$ put
\[
 w_{1,i}=-(d-1)B^i,\qquad w_{j,i}=B^i\quad(2\le j\le d).
\]
All column sums are zero. The nonpositive tuples are exactly those whose first label is weakly largest. Indeed a strictly larger positive label by itself outweighs the negative term. With first label weakly largest, equality is possible only when all labels agree. Consequently
\begin{equation}\label{eq:powersum}
 |D(w)|=\sum_{i=1}^k i^{d-1}
          =\frac{k^d}{d}+O_d(k^{d-1}).
\end{equation}
The error follows at once by upper and lower sums for the integral. This proves that $1/d$ is the infimum of full masses.
\end{example}

It follows that $\Phi_d(\zz)=1/d$. Each $E_w$ is nonincreasing in every coordinate, and changing $\xx$ to $\xx'$ changes the value by at most $\|\xx-\xx'\|_1$. These properties pass to the infimum. The full and empty boxes give
\begin{equation}\label{eq:Phi0}
 (1/d-\textstyle\sum_j x_j)_+\le\Phi_d(\xx)\le1/d.
\end{equation}
For later comparison, the elementary product bound also gives
\begin{equation}\label{eq:coarse}
 \frac{v_w(A)}{|\uu|_1}\le\frac{v_w(A)^{1-1/d}}d
\end{equation}
on nonempty boxes. Apply this to Example~\ref{ex:negative} and use \eqref{eq:powersum} to obtain $c_d\le d^{-2+1/d}$. We will improve the inequality to a strict one.

\subsection{Finite sharpness in three rows}

For three rows the lower bound on full mass can be made exact at each $k$ when actual admissible columns are available.

\begin{proposition}\label{prop:cubic}
Among all admissible arrays with three rows and $k$ columns, the minimum of $|D(w)|$ is
\[
 \frac{k(k+1)(2k+1)}6 .
\]
\end{proposition}

\begin{proof}
There are $k$ constant tuples and all contribute. For distinct $p,q$, group the six nonconstant words using just these two letters in three pairs. For a chosen row the first member uses $q$ in that row and $p$ in the other two. The second member exchanges $p$ and $q$. Their weights sum to the sum of the two column sums, so at least one contributes. Finally the six permutations of any three distinct letters fall into two cyclic orbits, each of which contributes at least one. Altogether
\[
 |D(w)|\ge k+3\binom{k}{2}+2\binom{k}{3}
          =\sum_{i=1}^k i^2 .
\]
Example~\ref{ex:negative} attains the bound.
\end{proof}

The qualification on actual columns matters. In applying an argument to border subrank we may have to copy each label many times to get admissible columns. A correction of order $1/k$ in normalized mass can disappear after copying. The leading term in Lemma~\ref{lem:cyclic} does not suffer this loss.

\section{Valuations and constant frames}\label{sec:valuation}

For border subrank we cannot directly choose a fixed weighted basis as in Proposition~\ref{prop:frame}. This section extracts a weaker statement. The diagonal target may have changed bases, and the extracted equations for the constant frames involve the entire nonpositive part of an array. The distinction between the negative and zero parts will determine the parameter count.

\subsection{Selecting an arc}

\begin{lemma}\label{lem:arc}
If $T\in\cB_{\nn,r}$ there exist matrices
\[
 A_j(t)\in K((t))^{n_j\times r}
\]
such that the coefficients of $T(A_1(t),\ldots,A_d(t))$ lie in $K[[t]]$ and reduce modulo $t$ to $\Delta_r$. Each $A_j(t)$ has rank $r$ over $K((t))$.
\end{lemma}

\begin{proof}
Consider the polynomial restriction map from the affine space of all matrix tuples into $\TT_{(r,\ldots,r)}$. Embed its source as the usual affine chart in projective space. Let $Z$ be the reduced closure of its graph in the product of that projective space with the target. The graph is closed on the chosen chart. It is a dense open subset of the irreducible $Z$, and projection to the target is proper. Therefore there is a closed point $z$ above $\Delta_r$. It is rational over $K$.

If this point is on the graph, constant matrices suffice. Otherwise an irreducible curve through $z$ meets the graph. Here are the details of the cutting argument. Work in an irreducible affine neighborhood of $z$ and choose a nonzero function $f$ vanishing on the complement of the graph there. In dimension at least two, choose a nonzero function in the maximal ideal of $z$ avoiding all height-one primes through $z$ containing $f$. There are only finitely many, by the principal ideal theorem and Noetherianity. Prime avoidance applies because the maximal ideal has height at least two. Each component of the cut through $z$ has codimension one and is not contained in $f=0$. Pick such a component with reduced structure and repeat with the restricted $f$ until dimension one. We used here the usual dimension formula for affine varieties \cite[Tag 07NB]{Stacks}.

Normalize this integral curve and choose a point over $z$. Its local ring is a discrete valuation ring, with residue field $K$ since normalization is finite for curves of finite type over a field \cite[Tag 0C44]{Stacks}. The completion is $K[[t]]$ for a uniformizer $t$. Indeed successive subtraction of residues writes each element uniquely as a series with coefficients in the given copy of $K$. Pulling back the source coordinates on the graph gives Laurent series. Pulling back target coordinates gives integral series with the required specialization.

Each flattening of $\Delta_r$ has rank $r$. A minor witnessing this is a unit after lifting to the power series ring. The flattening of the restricted form factors through the corresponding $A_j(t)$, so the latter must have full column rank.
\end{proof}

This argument uses no analytic curve selection or fractional-power series expansion. The choice of a parameter takes place on a normalized curve, which avoids any assumption on separability of a projection.

\subsection{Separating the powers from the varying frames}

\begin{proposition}\label{prop:arc}
For $T\in\cB_{\nn,r}$ there are constant frames $b_{j,i}$, integer weights $w_{j,i}$ with $1\le i\le r$, and a form $H$ equivalent to $\Delta_r$ on $d$ copies of $K^r$ such that
\begin{align}
 &\supp H\subseteq D(w), \label{eq:suppH}\\
 &T(b_I)=0 &&\text{when } w(I)<0,\label{eq:negative}\\
 &T(b_I)=H_I &&\text{when } w(I)=0.\label{eq:zero}
\end{align}
No column condition on $w$ is asserted at this stage.
\end{proposition}

\begin{proof}
Apply the Smith normal form over $K[[t]]$ to each matrix of Lemma~\ref{lem:arc} after multiplying it by a sufficiently large power of $t$. Undoing this multiplication gives
\[
 A_j(t)=B_j(t)\,\operatorname{diag}
       (t^{w_{j,1}},\ldots,t^{w_{j,r}})\, C_j(t)
\]
where $B_j(t)$ consists of $r$ columns of an invertible $n_j$-square matrix over $K[[t]]$, and $C_j(t)$ belongs to $\GL_r(K[[t]])$. Explicitly one can successively move a least-valuation nonzero entry to the top left, clear its column and row by integral operations since it divides all entries, and repeat on the smaller matrix. Full column rank gives exactly $r$ nonzero pivots.

Precompose the restricted form in slot $j$ with $C_j(t)^{-1}$. Integrality is preserved and reduction at zero now gives
\[
 H=\Delta_r(C_1(0)^{-1},\ldots,C_d(0)^{-1}).
\]
Write $B_{j,i}(t)$ for the $i$th column and $b_{j,i}=B_{j,i}(0)$. These are frames because the full matrices have invertible reduction. In the new expression each entry is
\begin{equation}\label{eq:valuation}
 t^{w(I)}T(B_{1,i_1}(t),\ldots,B_{d,i_d}(t)).
\end{equation}
The second factor has no pole. A positive exponent forces $H_I=0$. A negative exponent requires the second factor to have zero constant term. At exponent zero that constant term must equal $H_I$. This proves all three assertions.
\end{proof}

\begin{remark}\label{rem:direction}
For $w(I)<0$ the limit $H_I$ in \eqref{eq:valuation} could be nonzero. In that case it comes from a higher coefficient of the varying frames. Only $T(b_I)=0$ is imposed on the constant frames. Replacing these conditions by the cocharacter frame test would discard the effect exploited by \eqref{eq:move}.
\end{remark}

\section{Uniform marginal distributions}\label{sec:marginal}

The support of the form $H$ in Proposition~\ref{prop:arc} need not be a diagonal matching in the displayed bases. What we need is a distribution $\mu$ on its support such that
\[
  \sum_{I:i_j=a}\mu(I)=\frac1r
  \quad (1\le j\le d,\ 1\le a\le r).
\]
All probabilities, convex bodies and separation arguments below are over the real numbers. The support itself is computed over $K$.

\subsection{The diagonal and slices}

A slice in a $d$-linear form is a product of a linear form in one slot and a multilinear form in the other slots. Its distinguished slot may vary from term to term. Write $\operatorname{sr}(H)$ for the least number of slices summing to $H$. Slice rank is invariant under invertible substitutions, since a decomposition can be pulled back in either direction. The diagonal calculation below is a basic fact of the slice method, for which see \cite{Tao,Gowers}. We give the argument to keep the field hypotheses explicit.

\begin{lemma}\label{lem:sr}
Over every field and for $d\ge2$, $\operatorname{sr}(\Delta_R)=R$.
\end{lemma}

\begin{proof}
The diagonal expression gives the upper bound. For $d=2$ we have ordinary matrix rank. Suppose $d>2$ and there is a decomposition of length $s<R$, with $h$ slices using the last slot as distinguished slot. The common kernel of their $h$ linear forms has dimension at least $R-h$. A set of $R-h$ independent coordinate restrictions on that kernel can be prescribed simultaneously to take the value one. Choose a vector with these prescribed values and contract in the last slot. The $h$ slices disappear, the rest give at most $s-h$ slices, and the contraction of the diagonal restricts to a diagonal of length $R-h$ on the chosen coordinates. Induction contradicts $s-h<R-h$.
\end{proof}

Group the $N$ copies of each slot in a tensor power together, producing again a $d$-tensor. The grouped power of $\Delta_r$ is $\Delta_{r^N}$ after indexing coordinates by words. If $H$ is equivalent to $\Delta_r$, the grouped changes of basis are invertible. Consequently
\begin{equation}\label{eq:srpower}
 \operatorname{sr}(H^{\otimes N})=r^N .
\end{equation}

\subsection{A separation argument}

\begin{lemma}\label{lem:uniform}
If $H$ is equivalent to $\Delta_r$, then $\supp H$ supports a probability distribution with rational entries and all marginals uniform.
\end{lemma}

\begin{proof}
For every $I$ in the support form a vector in $\R^{dr}$ having a one at $(j,i_j)$ in each row and zeros elsewhere. The desired marginal vector has every entry $1/r$. If it is outside the convex hull of the support vectors, strict separation gives a linear functional having strictly larger value on every support vector than on the marginal vector. Subtract the mean of its coefficients within each row. The new coefficients $a_{j,i}$ then satisfy
\[
 \sum_i a_{j,i}=0,\qquad \sum_j a_{j,i_j}\ge\eps>0
      \quad\text{for }I\in\supp H.
\]

For a support entry of $H^{\otimes N}$, the sum of these weights over all its $N$ positions and $d$ rows is at least $N\eps$. Hence at least one row word $x\in[r]^N$ satisfies
\begin{equation}\label{eq:heavy}
 \sum_{\nu=1}^N a_{j,x_\nu}\ge N\eps/d.
\end{equation}
Under the uniform distribution on words the left side has mean zero and variance $N\sigma_j^2$, where $\sigma_j^2=r^{-1}\sum_i a_{j,i}^2$. By the second-moment bound at most
\[
 \frac{d^2\sigma_j^2}{N\eps^2}\,r^N
\]
words in row $j$ satisfy \eqref{eq:heavy}. Assign each nonzero entry to one witnessing pair of row and word. All entries assigned to a given pair sum to a slice since that slot's coordinate is fixed. Summing the bounds over the $d$ rows contradicts \eqref{eq:srpower} for sufficiently large $N$.

The marginal vector therefore lies in the convex hull. The system for the coefficients is rational. For instance, choose a representation using a minimal number of support vectors. They are affinely independent, for otherwise one can vary the coefficients until one becomes zero. Solving their independent rational equations gives rational coefficients.
\end{proof}

The same proof needs only the maximality \eqref{eq:srpower} for arbitrarily large $N$. It is a special case of the relationship between support distributions, instability and slice methods developed in \cite{BCCGNSU,CVZ,CLZ}. In particular no characteristic-zero moment map is required.

\begin{example}[Uniform marginals without a matching]\label{ex:parity}
Assume $\operatorname{char} K\ne2$. Take the order-three diagonal of length two and in each slot substitute the two linear forms $x_0+x_1$ and $x_0-x_1$. The support consists of the four binary words of even parity, and each nonzero entry is two. Uniform measure on the four words has uniform marginals. A matching of length two would require a complementary pair of words, which would have opposite parities. Thus a consistency condition based on choosing an actual matching of support entries could already fail in the smallest cubic format.
\end{example}

\subsection{Turning marginals into columns}

\begin{corollary}\label{cor:admissible}
For the array in Proposition~\ref{prop:arc}, one has
\begin{equation}\label{eq:transfer}
 \tau(w)\ge c_d,\qquad E_w(\xx)\ge\Phi_d(\xx),\qquad
 |D(w)|\ge r^d/d.
\end{equation}
A maximizing box for $\tau(w)$ satisfies \eqref{eq:den}.
\end{corollary}

\begin{proof}
Choose the distribution from Lemma~\ref{lem:uniform}, and let $k$ be a common denominator divisible by $r$. List each tuple $I$ exactly $k\mu(I)$ times. Make these tuples the columns of a new array, using the $j$th old weight indexed by $i_j$ in row $j$. Every column has nonpositive total by \eqref{eq:suppH}. Uniform marginals mean that every old label is copied exactly $k/r$ times in each row. Apply Corollary~\ref{cor:copy}, Definition~\ref{def:constant} and Lemma~\ref{lem:cyclic}. The proof of \eqref{eq:den} needs only $\tau\ge1/d^2$, now established for the original array.
\end{proof}

This use of copying changes the auxiliary array alone. The size of the restricted tensor in the subsequent dimension count stays exactly $r$. In particular no growth of the common denominators in Lemma~\ref{lem:uniform} affects that count.

\section{Dimension bounds from forced entries}\label{sec:necessary}

Write $N=\prod_j n_j$. We first give finite inequalities, before introducing any approximation concerning the number of labels. For $D\subseteq[r]^d$ write
\begin{equation}\label{eq:finiteexcess}
 \mathcal E_{\nn}(D)=
 \max_{A_j\subseteq[r]}\left(
 |D\cap\textstyle\prod_j A_j|-\sum_j n_j |A_j|
 \right).
\end{equation}
The maximum includes zero. For $D=D(w)$ with $r$ labels,
\begin{equation}\label{eq:scale}
 \mathcal E_{\nn}(D)=r^d E_w(\xx),\qquad
 x_j=n_j/r^{d-1}.
\end{equation}

\begin{lemma}[One box]\label{lem:boxdim}
Fix a sign pattern of the $r^d$ word weights and a box $A$ of side lengths $a_j$. The closure of the set of $T$ admitting the data of Proposition~\ref{prop:arc} for this pattern has dimension at most
\begin{equation}\label{eq:boxdim}
 N-|D(w)\cap A|+\sum_j n_j a_j+dr^2.
\end{equation}
\end{lemma}

\begin{proof}
Retain just the frame columns indexed by $A_j$ in each slot. They vary in a space of dimension $\sum_j n_j a_j$. Parametrize $H$ by $d$ invertible matrices of order $r$, costing at most $dr^2$ parameters. Keeping all such matrices gives an upper bound even if some choices do not obey the required support condition.

For each fixed parameter tuple prescribe the values in \eqref{eq:negative} and \eqref{eq:zero} inside $A$. The evaluations on the retained frames are independent linear coordinates of $T$ since each retained frame extends to a basis. The fibre of this relaxed problem is affine of dimension $N-|D(w)\cap A|$. The incidence has dimension at most \eqref{eq:boxdim}, and projection cannot increase dimension. Equivalently one can cover the frames by finitely many charts that complete them using fixed standard columns and read the prescribed coordinates on each chart.
\end{proof}

\begin{proposition}\label{prop:nec}
For all feasible $r$ and $\nn$,
\begin{equation}\label{eq:lowercodim}
 \co\cB_{\nn,r}\ge r^d\Phi_d(\xx)-dr^2.
\end{equation}
If $\cB_{\nn,r}$ is dense, there is a single array $w$ on $r$ labels satisfying \eqref{eq:transfer} and
\begin{equation}\label{eq:allboxes}
 |D(w)\cap A|\le \sum_j n_j a_j+dr^2
 \quad\text{for every box }A.
\end{equation}
\end{proposition}

\begin{proof}
There are only finitely many realizable sign patterns. For each one arising from actual arc data choose a representative array. Both $\tau$ and $E$ are determined by its nonpositive set, hence all representatives satisfy \eqref{eq:transfer}. Within this pattern take the strongest dimension bound of Lemma~\ref{lem:boxdim} over all boxes. Its codimension contribution is at least
\[
 \mathcal E_{\nn}(D(w))-dr^2
       \ \ge\ r^d\Phi_d(\xx)-dr^2.
\]
The dimension of a finite union of closed sets is their largest dimension. The union covers the border locus. This proves \eqref{eq:lowercodim}. If the border locus is dense, irreducibility implies that one of the pattern closures is the whole ambient space. Applying Lemma~\ref{lem:boxdim} for that pattern gives \eqref{eq:allboxes} simultaneously.
\end{proof}

The order of the choices matters. A different pattern for each box would not control the maximum in \eqref{eq:tau}.

\begin{corollary}\label{cor:nec}
If $\cB_{n,r}$ is dense in equal sides, then
\begin{equation}\label{eq:necgeneric}
 n\ge c_d r^{d-1}-(d/\eta_d)r .
\end{equation}
\end{corollary}

\begin{proof}
Use the array of Proposition~\ref{prop:nec} and its maximizing box for \eqref{eq:tau}. For this box $\sum_j a_j\ge\eta_d r$. Thus
\[
 c_d r^{d-1}\le
 \frac{|D(w)\cap A|}{\sum_j a_j}
 \le n+\frac{dr^2}{\sum_j a_j}
 \le n+(d/\eta_d)r .
\]
\end{proof}

\subsection{An elementary comparison to ordinary restrictions}

If exact restrictions to $\Delta_r$ occur on a dense set, then
\begin{equation}\label{eq:ordinary}
 r^{d-1}\le\sum_j n_j .
\end{equation}
Indeed all $r^d$ entries are prescribed in the full box once the frames are chosen, with the target fixed. The same affine-fibre argument now gives a dimension bound $N-r^d+r\sum_j n_j$. In equal sides \eqref{eq:ordinary} gives $Q\le(dn)^{1/(d-1)}$ generically. This loses a lower-order term compared with the exact formula of \cite{PSS}. The distinction from the border count is substantial. In the latter the frames are constrained on $D(w)$ only, and changes of target bases must also be allowed.

\subsection{The leading term at the largest target}

\begin{proof}[Proof of Theorem~\ref{thm:largest}]
For $r=n$ take the full box in Lemma~\ref{lem:boxdim}. Corollary~\ref{cor:admissible} yields
\[
 \dim\cB_{n,n}\le n^d-n^d/d+2dn^2 .
\]
For the opposite bound use Example~\ref{ex:negative} with $k=n$ and prescribe the diagonal on $D(w)$ in the standard bases. All other entries vary freely. The weights have column sums zero, so Proposition~\ref{prop:frame} places this affine space in $\HH_{n,n}$. Consequently
\[
 n^d-\sum_{i=1}^n i^{d-1}\le
 \dim\HH_{n,n}\le\dim\cB_{n,n}\le
 (1-1/d)n^d+2dn^2 .
\]
Now apply \eqref{eq:powersum} and $d\ge3$.
\end{proof}

The argument gives the maximal-locus estimate directly without a logarithmic error. In order three, the affine space on the left has dimension $(4n^3-3n^2-n)/6$. The sharper cubic border lower bound of \cite{Chang} includes contributions from changes of basis. Our argument for the leading term does not require the second-order contribution of those changes.

\section{A differential on a prescribed set of entries}\label{sec:differential}

To construct cocharacters for a large family of tensors, fix a set $D\subseteq[r]^d$ with all constant words in $D$. In this section we do not need the set to come from weights. For a form $P$ on $d$ copies of $K^r$, write $P|_D$ for its list of coefficients on $D$. Write $B=(B_1,\ldots,B_d)$ for a tuple of length-$r$ frames.

Consider the incidence
\begin{equation}\label{eq:inc}
 \mathcal I_D
    =\{(T,B):T(B_1,\ldots,B_d)|_D=\Delta_r|_D\}
\end{equation}
and let $\pi_D$ be projection onto $T$. The fibre over each frame tuple for the other projection is an affine space of dimension $N-|D|$. On a frame chart, complete each frame with standard columns, as in Lemma~\ref{lem:boxdim}. Taking coordinates in those bases identifies the incidence on that chart with the product of the frame chart and affine $(N-|D|)$-space. In particular $\mathcal I_D$ is smooth and irreducible. For irreducibility, the nonempty frame charts have nonempty pairwise overlaps and the incidence projects onto all frames.

\begin{lemma}[Raising weights]\label{lem:raise}
If $D=D(w)$ for an admissible $d$-by-$r$ array, then $\pi_D(\mathcal I_D)\subseteq\HH_{\nn,r}$.
\end{lemma}

\begin{proof}
Increase the first-row weight in column $i$ by $-\sum_j w_{j,i}$. The amount is nonnegative. The new weights have zero column sums. Any tuple with new weight at most zero already belonged to $D$. All equations of the frame test therefore hold.
\end{proof}

\subsection{The differential and its cokernel}

Let $B^0$ denote the first $r$ standard vectors in each slot. Choose $T^0$ restricting to $\Delta_r$ on this whole cube. Allow nonzero entries outside the cube only where exactly one index exceeds $r$. These entries are independent. For each slot $j$ write
\[
 m_j=n_j-r,\qquad W_j=(K^r)^*,\qquad
 W_{-j}=\bigotimes_{k\ne j}W_k .
\]
Choosing $T^0$ off the cube amounts to choosing $m_j$ arbitrary elements $S_{j,1},\ldots,S_{j,m_j}$ of $W_{-j}$ for each $j$. They are obtained by fixing the $j$th coordinate to $r+\ell$.

If we vary the frame entries below the first $r$ rows of $B_j^0$, the derivative of the restriction has terms
\begin{equation}\label{eq:variation}
   (v\otimes_j S_{j,\ell})|_D,\qquad v\in W_j .
\end{equation}
Here $\otimes_j$ places the first factor in position $j$. Indeed a frame perturbation with the single outside row $r+\ell$ equal to $v$ inserts $v(x_j)e_{r+\ell}$ in that slot. Multilinearity gives exactly \eqref{eq:variation}.

Write $L(S)$ for the span in $K^D$ of all the vectors in \eqref{eq:variation}. For fixed frames the derivative in the ambient tensor variables is the surjection
\[
 P_D:\TT_{\nn}\longrightarrow K^D,\qquad
          \dot T\longmapsto \dot T(B^0)|_D.
\]
The tangent equation of \eqref{eq:inc} says that the tensor variation and frame variation sum to zero on $D$. Hence the image of the differential of $\pi_D$ contains $P_D^{-1}(L(S))$. In particular
\begin{equation}\label{eq:diff}
 \co\operatorname{im}(d\pi_D)_{(T^0,B^0)}
     \le |D|-\dim L(S).
\end{equation}
We have only used some of the tangent variables. Omitting the others makes the inequality go in the displayed direction.

\begin{lemma}[Rank and image dimension]\label{lem:rank}
If $(d\pi_D)$ has rank at least $q$ at a point of $\mathcal I_D$, the closure of its image map $\pi_D(\mathcal I_D)$ has dimension at least $q$. At full rank the image contains a nonempty open subset of $\TT_{\nn}$.
\end{lemma}

\begin{proof}
In the frame chart the source is open in affine space. Take $q$ coordinate functions of the target whose differentials after pullback are independent at the point. They are independent over the rational function field of the chart by the nonzero minor. Suppose the functions satisfy a nonzero polynomial relation. Choose one of minimal total degree. Differentiation and independence force each partial derivative of this polynomial evaluated on the functions to vanish. Any nonzero partial derivative would contradict the degree choice. In characteristic zero this is impossible. In characteristic $p>0$, the polynomial would have all exponents divisible by $p$. As $K$ is algebraically closed it would be a $p$th power, again contradicting minimality. The $q$ pullbacks are algebraically independent, which proves the dimension bound. At full rank the image is dense and constructible by Chevalley's theorem, hence contains a nonempty open subset.
\end{proof}

This proof uses the differential in the sufficient direction only. It avoids inferring full rank from a dominance statement that could be inseparable.

\subsection{A family of obstructions}

Regard a functional on $K^D$ as a tensor $\lambda$ in $\bigotimes_j W_j^*$ with coefficients zero outside $D$. Let its $j$th flattening be
\[
  \lambda_j:W_j\longrightarrow W_{-j}^*,\qquad
  v\longmapsto\big(S\mapsto\lambda(v\otimes_j S)\big).
\]
For $\lambda\ne0$ set $a_j=\rk\lambda_j$ and $U_j=\ker\lambda_j$. Write
\[
 B_D(\aaat)=\max_{\substack{A_j\subseteq[r]\\ |A_j|=a_j}}
                   |D\cap\textstyle\prod_j A_j| .
\]
For fixed $\lambda$, a slice $S_{j,\ell}$ annihilated by all of $\lambda_j(W_j)$ satisfies $a_j$ independent linear equations. Since the choices of slices in different slots and at different outside labels are independent, the condition $\lambda|_{L(S)}=0$ costs precisely
\begin{equation}\label{eq:slicecost}
 \sum_j m_j a_j
\end{equation}
linear conditions in the slice parameters.

\begin{lemma}[Dimension of the rank stratum]\label{lem:rankstratum}
For $1\le a_j\le r$, the projective space of nonzero functionals supported on $D$ has a locally closed stratum with flattening ranks $\aaat$ (possibly empty). Its dimension is at most
\begin{equation}\label{eq:rankstratum}
 \sum_j a_j(r-a_j)+B_D(\aaat)-1.
\end{equation}
\end{lemma}

\begin{proof}
The tuple of kernels varies in a product of Grassmannians of dimension $\sum_j a_j(r-a_j)$. For fixed kernels, the functional vanishes whenever any factor is in its indicated kernel. Consequently it factors as a multilinear form on the quotients $W_j/U_j$. Pick $a_j$ coordinate basis vectors in $W_j$ mapping to a basis of the quotient. Their labels constitute a subset $A_j$. This is possible because the full coordinate list spans the quotient.

The values on the chosen box determine the functional. Among those values the ones outside $D$ are zero. Thus for fixed kernels there are at most $|D\cap\prod_j A_j|$ independent parameters before projectivization. Relations coming from other zero entries can reduce that number. The choices of subsets are finite, and the basis condition is open on the corresponding Grassmannian charts. The stratum is locally closed by minors and the kernel maps on it are regular on charts with a chosen nonzero rank minor. Adding the kernel dimension and subtracting one gives \eqref{eq:rankstratum}.
\end{proof}

The count would in general be incorrect if the kernels were fixed without charging for their choice. At the scale of Theorem~\ref{thm:profile} this charge is lower order. At the scale of a finite surjectivity test it appears explicitly.

\section{Deficiency and surjectivity}\label{sec:deficiency}

\begin{proposition}\label{prop:defect}
For a nonempty prescribed set $D$ as above let
\[
 \ell_{\nn}(D)=\max\left(0,\
 \max_{1\le a_j\le r}
 \left[B_D(\aaat)-\sum_j(n_j-2r+a_j)a_j\right]\right).
\]
There exist choices of the slices $S$ for which
\begin{equation}\label{eq:defect}
  |D|-\dim L(S)\le\ell_{\nn}(D).
\end{equation}
In particular $\pi_D(\mathcal I_D)$ has codimension at most $\ell_{\nn}(D)$. If $\ell_{\nn}(D)=0$, the image contains a nonempty open set.
\end{proposition}

\begin{proof}
Denote the affine space of slice parameters by $\mathcal P$. For a fixed positive rank tuple $\aaat$ consider the incidence of $S\in\mathcal P$ with projective functionals $[\lambda]$ of ranks $\aaat$ supported on $D$ and annihilating $L(S)$. By Lemma~\ref{lem:rankstratum} and \eqref{eq:slicecost} its dimension is at most
\begin{align*}
 \dim\mathcal P+\sum_j a_j(r-a_j)
      +B_D(\aaat)-1-\sum_j(n_j-r)a_j
  &\le\dim\mathcal P+\ell_{\nn}(D)-1 .
\end{align*}
Take the finite union over rank tuples. It equals the closed incidence with all nonzero projective annihilators. If a component has nondense image in $\mathcal P$, avoid the closure of its image. On each dominant component the general fibre has dimension at most $\ell_{\nn}(D)-1$, by the dimension formula and generic fibre dimension theorem \cite[Tag 05F6, Tag 07NB]{Stacks}. Intersect the corresponding open sets of $\mathcal P$. They have a common $K$-point since $\mathcal P$ is irreducible and $K$ is algebraically closed.

Over a chosen $S$ in this intersection the whole fibre is the projectivization of the annihilator of $L(S)$. Thus \eqref{eq:defect} follows, with the empty projectivization corresponding to a zero-dimensional vector space. Now use \eqref{eq:diff} and Lemma~\ref{lem:rank}.
\end{proof}

\begin{corollary}\label{cor:finite}
For any admissible $w$ on $r$ labels,
\begin{align}
 \co\HH_{\nn,r}
   &\le \mathcal E_{\nn}(D(w))+dr^2,\label{eq:finitecode}\\
 \co\HH_{\nn,r}&=0\quad\text{if }
 B_{D(w)}(\aaat)\le\sum_j(n_j-2r+a_j)a_j
           \quad(1\le a_j\le r).\label{eq:finitesurj}
\end{align}
In the second case the inequality $\hm\ge r$ holds on a nonempty open subset.
\end{corollary}

\begin{proof}
For each $a_j\in[1,r]$ we have $(2r-a_j)a_j\le r^2$. Therefore $\ell_{\nn}(D)\le\mathcal E_{\nn}(D)+dr^2$ by \eqref{eq:finiteexcess}. The displayed sufficient hypothesis gives $\ell_{\nn}(D)=0$ directly. Apply Lemma~\ref{lem:raise} and Proposition~\ref{prop:defect}.
\end{proof}

\begin{corollary}[Equal-side test]\label{cor:suff}
For equal sides and an admissible $w$ on $r$ labels, the inequality
\begin{equation}\label{eq:suff}
 n\ge \tau(w)r^{d-1}+2r-1
\end{equation}
implies $h_d(n)\ge r$.
\end{corollary}

\begin{proof}
For every positive rank tuple,
\[
 B_{D(w)}(\aaat)\le \tau(w)r^{d-1}\sum_j a_j
       \le\sum_j(n-2r+a_j)a_j .
\]
Use \eqref{eq:finitesurj}.
\end{proof}

\subsection{A finite interval for the one-parameter codimension}

The choices of boxes controlling the derivative and the choices controlling the necessary conditions coincide. For the one-parameter problem this yields a finite estimate without changing the number of columns.

\begin{theorem}\label{thm:finiteinterval}
Define
\[
 F_{\nn,r}=\min_{w\in\WW_{d,r}}\mathcal E_{\nn}(D(w)).
\]
Then
\begin{equation}\label{eq:interval}
 F_{\nn,r}\le\co\HH_{\nn,r}\le F_{\nn,r}+dr^2.
\end{equation}
Writing $c_{d,r}=\min_{w\in\WW_{d,r}}\tau(w)$, the least equal ambient side admitting size $r$ generically by a cocharacter lies between $c_{d,r}r^{d-1}$ and $\ceil{c_{d,r}r^{d-1}}+2r-1$.
\end{theorem}

\begin{proof}
For a cocharacter, Proposition~\ref{prop:frame} supplies actual frames with integral column sums zero. The target entries on each box inside $D(w)$ are fixed, so there are no target basis parameters to charge in Lemma~\ref{lem:boxdim}. The codimension of the resulting pattern closure is at least $\mathcal E_{\nn}(D(w))$. Take the finite union as before. For generic attainability in equal sides this gives $\tau(w)r^{d-1}\le n$ for some such array. The upper bounds follow from Corollaries~\ref{cor:finite} and \ref{cor:suff} by choosing minimizers.
\end{proof}

\begin{remark}
The loss of $dr^2$ in \eqref{eq:interval} comes from outside slice counts and moving kernels. In contrast, the loss of $dr^2$ in the lower bound \eqref{eq:lowercodim} came from arbitrary target basis matrices after a valuation step. There is no claim that these losses cancel.
\end{remark}

\subsection{What a box detects}

Take the three-row weights of Example~\ref{ex:negative} and let $k$ grow. Keep all labels of the first row but only the lowest fraction $b$ of the positive weights in each of the last two rows. Then the limiting mass is
\[
 \int_0^1\min(t,b)^2\,dt=b^2-\frac23 b^3,
\]
with denominator $1+2b$ in the ratio. For $b=1$ this gives $1/9$, while $b=3/4$ gives $9/80>1/9$. Consequently an estimate using the full count alone would miss a stricter necessary frame count for this particular pattern. The profile tracks these nonuniform choices, including when the available numbers of outside slices vary with the slot.

\section{Rounding simultaneous orders}\label{sec:rounding}

The definitions of $c_d$ and $\Phi_d$ have no bound on the number $k$ of columns. Using a fixed near-minimizer and repeating its columns gives qualitative limiting statements, but the size of that near-minimizer is uncontrolled. We need an error depending only on the desired output length $r$.

The rounding argument uses the classical method of allowing fractional counts to move while retaining a small set of constraints. Discrepancy for intervals in several permutations is studied in \cite{Bohus,SST,NN}. For context on partial coloring methods see \cite{LM}. Our particular requirement is a simultaneous approximation with repetitions allowed, starting with any number of equally weighted atoms. We include the reduction of the number of atoms, the rounding argument and the transfer to product masses.

\subsection{A prefix approximation lemma}

\begin{lemma}\label{lem:prefixround}
Let a set of $k$ atoms be given $d$ linear orders, and let its uniform probability measure be $\mu$. For $r\ge2$ there is a list of exactly $r$ atoms, allowing repetitions, whose uniform empirical measure $\nu$ satisfies
\begin{equation}\label{eq:prefixerror}
 |\mu(P)-\nu(P)|\le\delta_{d,r}
   :=\frac{5+4d\ceil{\log_2(2d(r+1)+1)}}{r}
\end{equation}
for every prefix $P$ in any of the orders.
\end{lemma}

\begin{proof}
In each order mark the prefixes ending at
\[
 \floor{ik/r},\quad\ceil{ik/r},\qquad 0\le i\le r.
\]
Duplicates do not matter. Let $M\le2d(r+1)$ be the number of marked prefix sets. Form the vector of their membership indicators at each atom. Their average is a convex combination of at most $M+1$ of these vectors. To see this, take a shortest convex representation and use affine independence as in the proof of Lemma~\ref{lem:uniform}. Hence there exists a probability measure $\mu'$ supported on at most $M+1$ atoms with the same masses as $\mu$ on the marked prefixes.

If $k<r$, all positions are marked. Otherwise consecutive marked positions in each order differ by at most $\ceil{k/r}$, so the original mass between them is at most $2/r$. Monotonicity and equality at the endpoints give
\[
 |\mu'(P)-\mu(P)|\le 2/r
\]
for every prefix, independently of the order.

Multiply the masses of $\mu'$ by $r$. These counts are nonnegative and sum to the integer $r$. Keep all integral counts fixed. Suppose that $s\ge4$ counts are not integral. In each of the $d$ orders list just these $s$ atoms. Group the list consecutively into blocks of $4d$, leaving a possible incomplete tail. Impose the following requirements on a new vector of these $s$ counts.
\begin{enumerate}
 \item Each count stays between its present floor and ceiling.
 \item The sum in each complete block in every order is preserved.
 \item The overall sum is preserved.
\end{enumerate}
The resulting bounded polytope is nonempty, since the current counts satisfy all requirements. There are at most
\[
 d\floor{s/(4d)}+1\le s/4+1\le s/2
\]
equality constraints. At a vertex at most this many variables are strictly between bounds. Otherwise a nonzero vector on those variables in the kernel of the constraints would give a short line segment through the vertex. Bound values are integral, so at most $s/2$ fractional counts remain.

During this change the sum over any prefix changes by at most $4d$. For the order in question each complete block in the prefix contributes zero change. There is at most one partially included block or one incomplete tail, and each variable changes by less than one. The argument is valid simultaneously in all orders.

Repeat with the remaining fractional variables and new blocks each time. After at most $\ceil{\log_2(M+1)}$ rounds fewer than four fractional counts remain. Their sum is integral. Round down and distribute the requisite number of unit increments among them. This adds at most three to any prefix error, preserves the total and keeps all counts nonnegative. Dividing by $r$ and including the initial approximation error proves \eqref{eq:prefixerror}.
\end{proof}

\subsection{From row errors to product errors}

\begin{proposition}\label{prop:round}
For each $w\in\WW_{d,k}$ and every $r\ge2$, one can select $r$ whole columns with repetitions to obtain $w'\in\WW_{d,r}$ such that
\begin{align}
 \sup_{\uu\in[0,1]^d}|V_{w'}(\uu)-V_w(\uu)|
       &\le d\delta_{d,r},\label{eq:massapprox}\\
 |E_{w'}(\xx)-E_w(\xx)|&\le d\delta_{d,r}\quad
                 \text{for every }\xx\ge\zz,\label{eq:Eapprox}\\
 |\tau(w')-\tau(w)|&\le d\delta_{d,r}/\eta_d .
                 \label{eq:tauapprox}
\end{align}
\end{proposition}

\begin{proof}
Order the original columns in each row by increasing weights, with any tie resolution. Apply Lemma~\ref{lem:prefixround} to these orders and retain the selected columns. The column condition is preserved since every selected atom brings its entire column.

Fix $\uu$. In each row $j$ let $\mu_j$ be the distribution of the weight of a uniform old label, and $\nu_j$ the distribution for a uniform new label. For every real $s$, the set of old labels of weight at most $s$ is a prefix, even when the last included weight is repeated. Thus
\[
 |\mu_j((-\infty,s])-\nu_j((-\infty,s])|
                         \le\delta_{d,r}.
\]
Restrict the old distribution to its lowest mass $u_j$, including the needed fraction of the last atom. Denote the resulting measure by $\mu_j^*$. Its total mass is $u_j$, and
\[
 \mu_j^*((-\infty,s])
          =\min\big(u_j,\mu_j((-\infty,s])\big).
\]
The same formula holds for $\nu_j^*$. Hence the discrepancy on every lower ray is still at most $\delta_{d,r}$.

By the fractional prefix characterization $V_w(\uu)$ is the measure of the set
\[
 \mathcal A=\{(s_1,\ldots,s_d):s_1+\cdots+s_d\le0\}
\]
under $\bigotimes_j\mu_j^*$. For $V_{w'}(\uu)$ use $\bigotimes_j\nu_j^*$. Replace one factor at a time in the product. With all the other coordinates fixed the section of $\mathcal A$ in this factor is a closed lower ray. Integrating its mass difference costs at most $\delta_{d,r}$ since the other measures have total masses at most one. This proves \eqref{eq:massapprox}.

Lemma~\ref{lem:fractional} gives the identity
\[
 E_w(\xx)=\max_{\uu\in[0,1]^d}
           \big(V_w(\uu)-\xx\cdot\uu\big).
\]
Both optimizations use the same domain and the same linear term, so \eqref{eq:Eapprox} follows, even for unbounded $\xx$. For $\tau(w)$ we may maximize the ratio of $V_w(\uu)$ to $|\uu|_1$ on the compact region $|\uu|_1\ge\eta_d$, by Lemmas~\ref{lem:fractional} and \ref{lem:cyclic}. The same is true for $w'$. Dividing \eqref{eq:massapprox} by this lower bound proves \eqref{eq:tauapprox}.
\end{proof}

\begin{remark}
Selecting entire columns is essential to retain the nonpositive sum condition. The independence used in the product comparison enters at a different stage. Once the new columns have been selected, the $d$ coordinates of a tuple in the count are independently chosen from their rows. No independence among the column selections of Lemma~\ref{lem:prefixround} is assumed.
\end{remark}

\subsection{Quantitative finite optimization}

For later use write
\[
 \Phi_{d,r}(\xx)=\min_{w\in\WW_{d,r}}E_w(\xx).
\]
Taking infima in Proposition~\ref{prop:round} gives
\begin{align}
 0\le\Phi_{d,r}(\xx)-\Phi_d(\xx)&\le d\delta_{d,r},
          \label{eq:finitephi}\\
 0\le c_{d,r}-c_d&\le d\delta_{d,r}/\eta_d .
          \label{eq:finitec}
\end{align}
In particular there is a uniform approximation by finite problems whose sizes do not depend on any unknown optimizer. These estimates do not require the infimum to be attained by an array of finite length.

For rational $\xx$ the finite problems have rational values. One can decide whether a prescribed subset $D\subseteq[r]^d$ occurs by requiring nonpositive sums on $D$, sums at least one off $D$, and the column inequalities. Integer feasibility here is equivalent to real feasibility. Indeed a nonempty rational polyhedron contains a rational point and multiplying by a common denominator preserves all inequalities. There are finitely many subsets to test, and finitely many boxes for each. Together with \eqref{eq:finitephi} and \eqref{eq:finitec} this supplies arbitrarily precise finite bounds, with no assertion of efficiency. In \eqref{eq:finitec} one may replace $\eta_d$ by one to obtain a rational error estimate.

\section{The common codimension profile}\label{sec:codim}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
The sharper finite inequalities are
\begin{equation}\label{eq:two-sided}
 \begin{aligned}
 r^d\Phi_d(\xx)-dr^2
   &\le\co\cB_{\nn,r}\\
   &\le\co\HH_{\nn,r}\\
   &\le r^d\Phi_d(\xx)+dr^d\delta_{d,r}+dr^2 .
 \end{aligned}
\end{equation}
The first inequality is Proposition~\ref{prop:nec}. The second uses inclusion of the one-parameter locus in the border locus. For the last inequality observe that
$F_{\nn,r}=r^d\Phi_{d,r}(\xx)$ by \eqref{eq:scale}. Apply Theorem~\ref{thm:finiteinterval} and \eqref{eq:finitephi}. Since $d\ge3$, the quadratic terms are within the claimed error, and \eqref{eq:Phi0} gives the two elementary bounds on the profile.
\end{proof}

\subsection{Consequences in three regimes}

Fix $d$ throughout. Allow $\nn$ to vary along any sequence with all $n_j\ge r$ and $r\to\infty$.

\begin{corollary}\label{cor:limits}
If $n_j/r^{d-1}\to x_j<\infty$ for all $j$, then
\[
 \lim_{r\to\infty}\frac{\co\cB_{\nn,r}}{r^d}
   =\lim_{r\to\infty}\frac{\co\HH_{\nn,r}}{r^d}
   =\Phi_d(\xx).
\]
In particular:
\begin{enumerate}
\item If $\max_j n_j=o(r^{d-1})$, the common limit is $1/d$.
\item If $\sum_j x_j<1/d$, both loci have positive limiting normalized codimension.
\item If any $x_j\ge1$, the common limit is zero.
\end{enumerate}
\end{corollary}

\begin{proof}
Use continuity of $\Phi_d$ and Theorem~\ref{thm:profile}. The first two conclusions follow from \eqref{eq:Phi0}. For the third use $v\le u_j$ for every box. Hence $v-\xx\cdot\uu\le0$ when $x_j\ge1$.
\end{proof}

In the third regime, for a finite format with $n_j\ge r^{d-1}$ there is also a direct exact-subrank argument. Restrict the other inputs to their first $r$ coordinates. For general $T$, the resulting map from $V_j$ to the space of forms on these other inputs is onto, by the full-rank minor condition. Lift the $r$ diagonal products through this map to get an exact restriction. This establishes generic attainability under the finite inequality. The statement about normalized codimension alone would not justify it at the boundary.

For comparison, the general argument of Section~\ref{sec:necessary} and the elementary affine construction give the following finite bounds, convenient when the terms $n_j$ are small on the scale $r^{d-1}$:
\begin{equation}\label{eq:small}
 \frac{r^d}{d}-r\sum_j n_j-dr^2
 \ \le\ \co\cB_{\nn,r}
 \ \le\ \co\HH_{\nn,r}
 \ \le\ \sum_{i=1}^r i^{d-1}.
\end{equation}
In the last inequality prescribe the entries from Example~\ref{ex:negative} on the first $r$ vectors of each slot. Additional basis vectors receive large positive weights, so all entries outside that cube are free. For instance whenever $n_j=O(r)$ the error in either codimension is $O_d(r^{d-1})$ with a constant depending also on the bounds for $n_j/r$.

\subsection{Vanishing along a ray}

Fix $\pp=(p_1,\ldots,p_d)$ with $p_j>0$. For each $w$ put
\begin{align}
 \tau_{\pp}(w)&=\max_{A_j\ne\varnothing}
                \frac{v_w(A)}{\pp\cdot\uu(A)},\\
 c_d(\pp)&=\inf_{k\ge1,\,w\in\WW_{d,k}}\tau_{\pp}(w).
\end{align}
Thus $c_d(\ee)=c_d$. Write $p_-=\min_j p_j$ and $p_+=\max_j p_j$. The full box and the product bound give
\begin{equation}\label{eq:raydenom}
 \tau_{\pp}(w)\ge\frac{1}{d\sum_jp_j},\qquad
 |\uu|_1\ge\eta_{d,\pp}
   :=\left(\frac{d^{d-1}p_-}{\sum_j p_j}\right)^{1/(d-1)}
\end{equation}
at a maximizing box for an admissible array. For the second inequality use
\[
 \frac{v_w(A)}{\pp\cdot\uu}\le
       \frac{|\uu|_1^{d-1}}{d^d p_-}.
\]
The same lower bounds hold for the arrays arising from arcs by the copying argument. Comparison with $\tau$ gives
\[
 c_d/p_+\ \le\ c_d(\pp)\ \le\ c_d/p_- .
\]

\begin{proposition}\label{prop:ray}
For every $t\ge0$,
\begin{equation}\label{eq:ray}
 \begin{aligned}
 p_-\,\eta_{d,\pp}\,(c_d(\pp)-t)_+
      &\le\Phi_d(t\pp)\\
      &\le\left(\sum_jp_j\right)(c_d(\pp)-t)_+ .
 \end{aligned}
\end{equation}
Thus the zero set of $\Phi_d$ on the ray consists exactly of $t\ge c_d(\pp)$.
\end{proposition}

\begin{proof}
At a maximizing box for $\tau_{\pp}$ the excess is
$(\tau_{\pp}(w)-t)\pp\cdot\uu$. If the first factor is positive, bound the second below using \eqref{eq:raydenom}. Otherwise the empty box gives zero. For any box the excess is at most
$(\tau_{\pp}(w)-t)_+\sum_jp_j$. The estimates persist on taking the infimum because $s\mapsto(s-t)_+$ is continuous and nondecreasing.
\end{proof}

This proposition locates the transition of the normalized codimension with a quantitative estimate on both sides of the defining infimum. In particular the constants of generic attainability will be intrinsic to the asymptotic profile, even though the finite sufficient condition uses the stronger full-rank test.

\section{Inverting the generic threshold}\label{sec:generic}

We give the inversion in rectangular formats. Let
\[
 n_j(N)=\floor{Np_j},\qquad
 \nn(N)=(n_1(N),\ldots,n_d(N))
\]
for integers $N$ large enough that all $n_j(N)$ are positive. Denote the corresponding generic subranks by $b_{\pp}(N)$ and $h_{\pp}(N)$ in the border and one-parameter settings.

\begin{theorem}\label{thm:rect}
For fixed $\pp$ as above,
\begin{align}
 b_{\pp}(N)&=(N/c_d(\pp))^{1/(d-1)}
                +O_{d,\pp}(\log(2N)),\\
 h_{\pp}(N)&=(N/c_d(\pp))^{1/(d-1)}
                +O_{d,\pp}(\log(2N)).
\end{align}
In the upper bound on each value the error can be taken to be $O_{d,\pp}(1)$.
\end{theorem}

\begin{proof}
We first establish a necessary estimate. Assume that $\bs\ge r$ on a dense subset. By Proposition~\ref{prop:nec} choose the sign pattern that works for every box, then a maximizing box for $\tau_{\pp}$. By Corollary~\ref{cor:copy} applied to the rational uniform list of support tuples, the array has $\tau_{\pp}(w)\ge c_d(\pp)$. Indeed the proof of \eqref{eq:frac} also works with the denominator $\pp\cdot\uu$. From \eqref{eq:allboxes} we obtain
\[
 \begin{aligned}
 c_d(\pp) r^{d-1}
 &\le \frac{|D(w)\cap A|}{\sum_j p_j a_j}\\
 &\le N+\frac{dr^2}{\sum_jp_j a_j}
 \le N+\frac{dr}{p_-\eta_{d,\pp}} .
 \end{aligned}
\]
Here $r\le\min n_j(N)$ is automatic.

For sufficiency, the proof of Proposition~\ref{prop:round} gives an admissible array with $r$ labels and
\[
 \tau_{\pp}(w)\le c_d(\pp)+\frac{d\delta_{d,r}}{p_-\eta_{d,\pp}} .
\]
To justify the minimum, take the infimum over all starting arrays and then use the finiteness of the output sign patterns. For every box,
\[
 |D(w)\cap A|\le \tau_{\pp}(w) r^{d-1}\sum_j p_j a_j .
\]
The hypothesis of \eqref{eq:finitesurj} holds whenever
\[
 N\ \ge\ \tau_{\pp}(w)r^{d-1}+\frac{2r}{p_-}.
\]
Indeed the floor costs at most one and $a_j\ge1$ for a rank tuple. The same inequality ensures the sides are at least $r$.

Let $c=c_d(\pp)>0$ and $e=d-1\ge2$. We have proved, with constants depending only on $d,\pp$, that
\begin{align}
 b_{\pp}(N)\ge r&\ \Longrightarrow\ N\ge c r^e-C_1r,\label{eq:invabove}\\
 N\ge c r^e+C_2 r^{e-1}\log(2r)
           &\ \Longrightarrow\ h_{\pp}(N)\ge r
                    \qquad(r\ge2).\label{eq:invbelow}
\end{align}
The last estimate uses $r\le r^{e-1}$. Set $R=(N/c)^{1/e}$. If $r=b_{\pp}(N)>R$, then
\[
 c(r-R)r^{e-1}\le c(r^e-R^e)\le C_1r .
\]
This proves the claimed constant upper error. For the other direction take $r=\floor{R-C_3\log(2R)}$, with $C_3>C_2/c$. For large $R$ one has $2\le r\le R$ and
\[
 N-cr^e\ge c(R-r)r^{e-1}
          \ge C_2 r^{e-1}\log(2r).
\]
Use \eqref{eq:invbelow} and $h_{\pp}(N)\le b_{\pp}(N)$ to conclude.
\end{proof}

\begin{corollary}\label{cor:threshold}
The least $n$ for which $\bs\ge r$ holds generically in equal sides and the analogous least $n$ for $\hm$ are both
\[
 c_d r^{d-1}+O_d(r^{d-2}\log(2r)).
\]
The two generic values in a given equal-side format differ by at most $O_d(\log(2n))$.
\end{corollary}

\begin{proof}
Use \eqref{eq:invabove}--\eqref{eq:invbelow} with $\pp=\ee$. For monotonicity, if a general tensor has the property, restrict to those coordinates in a larger ambient tensor. The inverse image of a dense open subset under that coordinate projection is dense open. Frame extension gives the one-parameter result and composition of restrictions gives the border result.
\end{proof}

It is useful to note where the logarithm enters. There is no logarithm in either Lemma~\ref{lem:boxdim} or Proposition~\ref{prop:defect}. A family of explicit $r$-column arrays with $\tau(w)\le\gamma+O_d(1/r)$ gives
\[
 h_d(n)\ge (n/\gamma)^{1/(d-1)}-O_d(1)
\]
for $\gamma>0$, by \eqref{eq:suff} and the same inversion. We will use this stronger form with a particular $\gamma$.

\section{Equal marginal distributions}\label{sec:symmetric}

Example~\ref{ex:negative} makes nonpositive membership mostly depend on the slot containing the largest scale. Its rows have very different distributions. Here the scale still decides the comparison but the negative slot changes with the column. This allows us to control the most restrictive box more precisely.

\subsection{The array}

For an integer $B>d$ and $q\ge1$, index $dq$ columns by pairs $(i,a)\in[q]\times[d]$. Define
\begin{equation}\label{eq:balanced}
 w_{j,(i,a)}=
   \begin{cases}
      -(d-1)B^i & j=a,\\
      B^i & j\ne a.
   \end{cases}
\end{equation}
Write $w^{[q]}$ for this admissible array. Each row has the same distribution. The joint law used in the tuple count has independent rows. In each row the exponent $i$ is uniform on $[q]$, and independently the sign is negative with probability $1/d$. When the largest exponent in a tuple occurs only once, the tuple belongs to $D$ exactly when that entry is negative provided the scale is sufficiently large. In what follows take
\[
 B>(d-1)^2+d
\]
so that even a largest positive entry exceeds the sum of the absolute values of the smaller negative entries. This last requirement is stronger than the one used in Example~\ref{ex:negative}.

\begin{lemma}[Equal sides of an extremal fractional box]\label{lem:equal}
If all rows have the same distribution of weights, $V_w(\uu)$ at fixed $|\uu|_1$ is maximized at equal coordinates. In particular
\[
 \tau(w)=\max_{0<u\le1}\frac{V_w(u\ee)}{du}.
\]
The same reduction holds for $E_w(t\ee)$, allowing $u=0$.
\end{lemma}

\begin{proof}
Use the nondecreasing quantile function $g$ for the common weight distribution on $[0,1]$. Values at finitely many break points are immaterial. By the fractional prefix description,
\begin{equation}\label{eq:quantile}
 V_w(\uu)=\int_{\prod_j[0,u_j]}
       \one_{\{\sum_j g(t_j)\le0\}}\,d\mathbf t .
\end{equation}
Fix the coordinates other than a chosen pair, and integrate them out. The resulting integrand $f(x,y)$ is symmetric, nonnegative and nonincreasing separately in its two arguments. For $a\le b$ let $m=(a+b)/2$. Replacing the rectangle $[0,a]\times[0,b]$ by $[0,m]^2$ loses the strip $[0,a]\times[m,b]$ and gains $[a,m]\times[0,m]$ up to null boundaries. Interchange the coordinates of the lost strip and shift its first coordinate down by $m-a$. This maps it into $[a,m]\times[0,a]$ preserving area and weakly increasing $f$. Thus averaging two coordinates does not lower the integral.

For completeness choose a maximizer on the compact set of fixed total mass having least sum of squares of the side lengths. If two lengths differ, averaging them preserves maximality and strictly lowers this sum of squares. Thus all lengths coincide. Lemma~\ref{lem:fractional} now gives the two assertions.
\end{proof}

\subsection{Evaluating the limiting masses}

Define the functions
\[
 b(u)=\frac{(du-1)_+}{d-1},\qquad
 f_d(u)=u^d-\frac{d-1}{d}\,b(u)^d\qquad(0\le u\le1)
\]
and set
\begin{equation}\label{eq:gamma}
 \gamma_d=\max_{0<u\le1}\frac{f_d(u)}{du}.
\end{equation}
The ratio extends continuously by zero at zero.

\begin{proposition}\label{prop:explicit}
Uniformly in $u\in[0,1]$,
\[
 |V_{w^{[q]}}(u\ee)-f_d(u)|\le\binom d2\,q^{-1}.
\]
In particular
\[
 \tau(w^{[q]})=\gamma_d+O_d(1/q),\qquad
 \Phi_d(t\ee)\le\max_{0\le u\le1}\big(f_d(u)-dtu\big)
           \quad(t\ge0).
\]
\end{proposition}

\begin{proof}
Represent the level in row $j$ by $\ceil{qX_j}$ with $X_j$ uniform on $(0,1)$, independently across the rows and of the signs. Resolve ties in the quantile order by the continuous variable $X_j$, in decreasing order for negatives and increasing order for positives. With sign fixed, equal levels have exactly the same weight, so this realizes the fractional prefixes.

The probability of some pair of equal levels is at most $\binom d2/q$. Outside this event the actual nonpositive test is exactly that the row with largest $X_j$ has negative sign. It suffices to compute the probability of the latter event with all row prefixes of mass $u$ imposed, without imposing any distinctness of the rounded levels.

For $u\le1/d$ every retained sign is negative, so the probability is $u^d$. For $u\ge1/d$ the prefix keeps all negatives, and keeps a positive sign only when $X_j\le b(u)$. Fix the largest $X_j=x$ and require its sign to be negative. Its sign probability $1/d$ cancels the choice of $d$ possible rows. Each other retained row with smaller scale has probability
\[
 \frac{x}d+\frac{d-1}d\min(x,b(u)).
\]
Thus, putting $b=b(u)$, the desired probability is
\begin{align*}
 \int_0^b x^{d-1}\,dx+
 \int_b^1\left(\frac{x+(d-1)b}d\right)^{d-1}dx
 &=\frac{b^d}d+u^d-b^d\\
 &=f_d(u).
\end{align*}
This proves the uniform estimate.

Lemma~\ref{lem:equal} and the denominator bound \eqref{eq:den} allow us to restrict the finite maximum to $du\ge\eta_d$. Concretely start with a maximizing box and smooth its side lengths, preserving their sum. The limiting maximum can be restricted in the same way. Indeed $f_d(1)/d=1/d^2$ while $f_d(u)/(du)\le u^{d-1}/d$. Dividing by $du$ now proves the estimate on $\tau$. For $E_{w^{[q]}}(t\ee)$ no division is needed. Pass to the limit in the upper bound on the infimum to get the asserted profile estimate.
\end{proof}

\begin{lemma}\label{lem:strictgamma}
For every $d\ge3$ one has
\[
 \frac1{d^2}<\gamma_d<d^{-2+1/d}.
\]
\end{lemma}

\begin{proof}
At $u=1$ one has $f_d(1)=1/d$ and $f_d'(1)=0$ as a left derivative. Thus the derivative of $f_d(u)/(du)$ there is $-1/d^2$. Moving left increases the ratio for a sufficiently small displacement.

For the upper bound, the probabilistic description gives
\[
 f_d(u)\le \min(u^d,1/d).
\]
The upper envelope after division by $du$ is strictly increasing up to $u_0=d^{-1/d}$ and strictly decreasing thereafter. Its maximum is $d^{-2+1/d}$. Since $u_0>1/d$, one has $b(u_0)>0$ and $f_d(u_0)<u_0^d$. The continuous ratio therefore cannot attain the envelope maximum anywhere.
\end{proof}

\subsection{Arbitrary target size and the cubic constant}

\begin{corollary}\label{cor:explicit}
For each $r\ge d$ there is an admissible $d$-by-$r$ array with
\[
 \tau(w)\le\gamma_d+O_d(1/r).
\]
Consequently
\[
 h_d(n)\ge(n/\gamma_d)^{1/(d-1)}-O_d(1).
\]
\end{corollary}

\begin{proof}
Take $q=\floor{r/d}$ and append $r-dq$ arbitrary copies of columns of $w^{[q]}$. In each row the change of measure on any lower ray is at most $(r-dq)/r<d/r$ by the convex combination formula for appending observations. The proof of \eqref{eq:massapprox} and \eqref{eq:tauapprox} applies with this discrepancy, including the denominator bounds. Use Proposition~\ref{prop:explicit}, Corollary~\ref{cor:suff} and the inversion following Corollary~\ref{cor:threshold}.
\end{proof}

\begin{proposition}\label{prop:three}
The number $\gamma_3$ is $g(u_*)/36$, where
\[
 g(u)=-15u^2+27u-9+1/u
\]
and $u_*$ is the unique root in $(1/2,1)$ of $30u^3-27u^2+1=0$. In particular $\gamma_3<3/25$.
\end{proposition}

\begin{proof}
For $u\le1/2$ the ratio in \eqref{eq:gamma} is at most $u^2/3\le1/12$, smaller than its value at one. For $u\in[1/2,1]$ expansion gives $f_3(u)/(3u)=g(u)/36$. Now
\[
 g'(u)=-30u+27-1/u^2,\qquad
 g''(u)=-30+2/u^3\le-14.
\]
The first derivative is positive at $1/2$ and negative at one. Its unique zero gives the claimed maximum. For a rational certificate use $a=6/7$ and the quadratic upper bound
\[
 g(u)\le g(a)+g'(a)(u-a)-7(u-a)^2
       \le g(a)+\frac{g'(a)^2}{28}.
\]
In fact $g(a)=1261/294$ and $g'(a)=-19/252$. Thus $g(a)<43/10$ and $|g'(a)|<1/10$. The right side is less than $108/25$, which proves the bound upon division by $36$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:generic}]
The two asymptotic formulas follow from Theorem~\ref{thm:rect} with $\pp=\ee$. The lower bound on $c_d$ is Lemma~\ref{lem:cyclic}. Proposition~\ref{prop:explicit} gives $c_d\le\gamma_d$, so Lemma~\ref{lem:strictgamma} proves the strict upper bound. For $d=3$ use Proposition~\ref{prop:three} and Corollary~\ref{cor:explicit} to obtain the stated lower bound on $h_3(n)$. The upper bound follows from $c_3\ge1/9$ and the constant upper error of Theorem~\ref{thm:rect}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=9.2cm,y=40cm,>=Latex]
\draw[->,ink] (0,0)--(1.055,0) node[right] {$u$};
\draw[->,ink] (0,0)--(0,.19) node[above] {$v/(3u)$};
\foreach \x/\lab in {.333333/{1/3},.5/{1/2},.693361/{3^{-1/3}},1/{1}}{
 \draw[ink] (\x,0)--(\x,-.002) node[below] {$\lab$};
}
\draw[gray,dashed] (0,.111111)node[left,ink] {$1/9$} --(1,.111111);
\draw[gray,dashed] (0,.16025)node[left,ink] {$3^{-5/3}$} --(.693361,.16025)--(.693361,0);
\draw[clay,thick,domain=.333333:.693361,samples=70] plot (\x,{\x*\x/3});
\draw[clay,thick,domain=.693361:1,samples=70] plot (\x,{1/(9*\x)});
\draw[sea,very thick,domain=0:.333333,samples=60] plot (\x,{\x*\x/3});
\draw[sea,very thick,domain=.333333:1,samples=110] plot (\x,{(-15*\x*\x+27*\x-9+1/\x)/36});
\node[clay] at (.45,.174){envelope};
\node[sea] at (.78,.078){equal marginals};
\end{tikzpicture}
\caption{For $d=3$ the fractional prefix mass $v=f_3(u)$ gives the lower curve for the ratio. The upper envelope uses only the product bound and full mass. Its peak is strictly above the maximum for the specified arrays.}
\end{figure}

\section{Comparisons and further questions}\label{sec:discussion}

\subsection{Two different separations}

The results distinguish three operations on a tensor. In fixed order and large equal sides the ordinary and one-parameter values for a general tensor differ by a positive proportion of $n^{1/(d-1)}$. Indeed \eqref{eq:ordinary} and Corollary~\ref{cor:explicit} give
\begin{equation}\label{eq:ordinarygap}
 \begin{aligned}
 h_d(n)-Q_{\mathrm{gen}}(n)
 &\ge \left(\gamma_d^{-1/(d-1)}
                  -d^{1/(d-1)}\right)n^{1/(d-1)}-O_d(1).
 \end{aligned}
\end{equation}
The coefficient is positive by Lemma~\ref{lem:strictgamma}. For the same general tensors, the one-parameter and border values differ by at most a logarithm. In contrast the binary example of Section~\ref{sec:explicit} has $Q=\hm$ and $\bs=2\hm$.

The difference between these two assertions rests on the role of frames. In obtaining the large-dimensional families we have complete freedom to specify outside slices before projecting the incidence. For the pointwise obstruction the tensor is already fixed and the same contractions have to meet all the prescribed zeros. The two moving graphs of Figure~\ref{fig:graphs} exploit precisely this difference.

\subsection{Border rank and tensor powers}

The present estimates concern the diagonal as a target of a restriction. They do not give estimates of ordinary border rank, where the diagonal is a source and one minimizes its size. Nor is a large generic value a statement about the powers of a single fixed tensor. The asymptotic spectrum framework of Strassen \cite{Strassen} and its developments \cite{CVZ,CGZ} address related questions in which growth under powers is fundamental. The only tensor powers essential to our proof are powers of an already diagonal-equivalent tensor, in Lemma~\ref{lem:uniform}.

\subsection{Open quantitative distinctions}

The first unresolved quantity in the generic problem is already the three-row infimum
\[
 \frac19\le c_3\le\gamma_3<\frac3{25}.
\]
One may ask whether equal row marginals suffice for this infimum, or whether asymmetric distributions yield a smaller extremal ratio. Equal marginals were imposed on the construction in \eqref{eq:balanced}. Averaging the rows of an arbitrary admissible array would change the product distribution in \eqref{eq:quantile}. The smoothing of side lengths in Lemma~\ref{lem:equal} does not justify such an averaging of distributions.

A second question concerns the gap between $c_{d,r}$ and $c_d$. A bound $O_d(1/r)$ in \eqref{eq:finitec} would replace the logarithm in Theorem~\ref{thm:generic} by a constant. For general orders on a finite set there are logarithmic lower bounds on interval discrepancy already for three permutations \cite{NN}. These do not by themselves decide the question here. Our optimization permits changing the array, and the objective is a maximum of product masses rather than a prescribed full list of prefix counts.

Finally, in the pointwise question one can ask whether there is a separation for a three-tensor or a family for which $\bs-\hm$ is unbounded. The examples in Section~\ref{sec:explicit} have arbitrarily large $\bs$ but the obstruction proved here only excludes equality at the largest feasible target. A lower-dimensional cocharacter target need not yield bases in all initial slots. The pivot permutations in Lemma~\ref{lem:tri} would then have to be replaced by injections, and the equality of total letter sums in Lemma~\ref{lem:recover} would require a new argument.

\subsection{A comparison with structured tensors}

One application of the distinction between the two directions of degeneration is the following elementary rigidity observation. Suppose a tensor of equal sides $n$ has both border rank at most $n$ and border subrank $n$. Then its full orbit closure coincides with that of $\Delta_n$. Indeed the first condition puts it in the orbit closure of $\Delta_n$, since a sum of $n$ pure tensors is a restriction of $\Delta_n$ and singular maps are limits of invertible maps. The second condition gives the reverse inclusion. Each orbit is constructible and dense in the common irreducible closure, so the two orbits intersect. The tensor is itself equivalent to $\Delta_n$.

In particular the large family in Theorem~\ref{thm:largest} cannot arise by finding more minimal-border-rank tensors. Maximal border subrank forces concision by the flattening bound, but imposing minimal border rank as well restricts the answer to one orbit. For the geometry of minimal border rank and its links to degenerations of algebras see \cite{BL,JLP}. The investigation of higher-order structure tensors in \cite{ChGZ} concerns fixed algebraic multiplication laws. The dimension estimates here are for the ambient multilinear space. Passing to a subvariety defined by identities of an algebra would require checking that the permitted outside slices remain sufficiently free.

\end{document}